\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=24mm,headheight=23pt,headsep=7mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor,tikz,fancyhdr,microtype}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{15334D}
\definecolor{teal}{HTML}{006779}
\definecolor{rust}{HTML}{A14323}
\definecolor{rulegray}{HTML}{AEC5CD}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Saman Farhat},pdftitle={Ordered spins on gain graphs. Reconstruction, positivity and chromatic roots},
 pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulegray}\leaders\hrule height .45pt\hfill}}
\newtheoremstyle{result}{8pt}{7pt}{\itshape}{}{\color{ink}\bfseries}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{main}{Theorem}

\newtheorem{lem}{Lemma}
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{\color{teal}#1.}\enspace}
\newcommand{\G}{\Gamma}
\newcommand{\saf}{\mathsf S}
\newcommand{\Sle}{\saf^{\le}_{D,Q}}
\newcommand{\Slt}{\saf^{<}_{D,Q}}
\newcommand{\Dia}{\diamond}
\newcommand{\Wh}{\widehat{\mathsf S}}
\newcommand{\Om}{\Omega}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\zz}{\mathbb Z}
\newcommand{\mini}[1]{\textsf{\small\color{teal}#1}}
\tikzset{ar/.style={-{Stealth[length=2.1mm]},draw=ink,line width=.82pt},
 hot/.style={ar,draw=rust,line width=1.1pt},
 dot/.style={circle,fill=teal,inner sep=2.35pt},
 pt/.style={circle,draw=ink,fill=white,minimum size=6.7mm,inner sep=1.5pt,line width=.8pt},
 pinpt/.style={circle,draw=rust,fill=rust!7,minimum size=6.7mm,inner sep=1.5pt,line width=.8pt}}

\newcommand{\FF}{\mathbb F}
\newcommand{\code}{\gamma}
\newcommand{\E}{\mathbb E}

\newcommand{\ac}{\operatorname{act}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\DD}{\mathcal D}
\newcommand{\pr}{\mathbb P}
\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf{1}}
\newcommand{\op}{^{\mathrm{op}}}
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\twonorm}[1]{\lVert#1\rVert_2}
\newcommand{\tr}{\mathsf T}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Ordered spins on gain graphs}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Ordered spins on gain graphs: Reconstruction, positivity and chromatic roots},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Ordered spins on gain graphs: Reconstruction, positivity and chromatic roots}{Saman Farhat}

\begin{abstract}\noindent
An acyclic gain digraph is an acyclic orientation of a finite simple
graph whose arcs carry gains in a fixed finite group. Each vertex
receives a spin from a finite partially ordered set $Q$, a target, on
which the group acts by order automorphisms. An arc succeeds if its
head spin is at least the tail spin transported by the gain. How much
do the counting polynomials remember about the digraph, and how does
the order on $Q$ affect the roots of those counting assignments with
no successful arc?

The polynomials that count successes, taken over all targets, recover
every digraph without a balanced shortcut, an arc that duplicates a directed path in both ends
and gain, up to directed isomorphism and switching, an independent
change of group coordinates at each vertex. One balanced shortcut can
prevent recovery. Giving a successful arc weight $2^h$, where $h$ is
the size of the interval of spins from its transported tail spin to
its head spin, restores recovery: for each bound $N$ and finite group,
one integer from a single target of polynomial size, on which the
group acts freely, determines every digraph with at most $N$ vertices.

Let one target reconstruct all digraphs with at most $N$ vertices and
also keep the roots of two avoidance polynomials, formed from all arc
subsets and from those meeting every directed cut, out of the disk
$|z|\le R$ for every connected digraph. For a fixed group and $R>0$
this costs $2^{\Theta(N)}$
spins, even if only positive roots in $(0,R)$ are excluded for one
polynomial. Among targets made of rows of equal size, each lying
below the next, that satisfy two size conditions, the minimum is
asymptotic to $R2^N$.

Order in the target is what makes this costly. A positive interval is
free of roots for every connected digraph exactly for antichains
whose point stabilizers form a chain, the spins of each stabilizer
being at least as many as those of all smaller stabilizers together.
Every other target has positive roots approaching zero. Every target
that reconstructs all digraphs on at least three vertices has two
comparable spins, and every fixed target with two comparable spins
has positive roots that approach zero exponentially fast as the number
of vertices grows, even at maximum degree three. We characterize the
targets that agree on every digraph and its reversal, with all arcs
reversed and gains inverted, and those for which degree two suffices.
\end{abstract}
\sect{Introduction}\label{sec:intro}

A gain digraph assigns a group element $g_{vw}$, the \emph{gain}, to
each arc $vw$. Reading an arc backwards gives the inverse gain, and
along a directed path the gains are multiplied in travel order.
Suppose the group acts on a set $Q$ of spins. A spin assignment gives
each vertex a spin. In Zaslavsky's model~\cite{Z}, the assignment
satisfies an arc if the gain transports the tail spin to the head
spin. If $Q$ is partially ordered
and the action preserves the order, we can ask a directional question.
Does the head spin dominate the transported spin?
\[
               a_vg_{vw}=a_w
        \qquad\longrightarrow\qquad
               a_vg_{vw}\le_Q a_w .
\]
When $Q$ is an antichain this is the original equality test. An order
that is not an antichain can reveal the direction of an arc. It also
introduces a problem. Along a path, successful comparisons compose
and imply a comparison between the endpoints. An arc joining them
with the same gain as the path must then succeed whenever the path
does, and it can be hard to detect.

\head{One polynomial, two evaluations}
For $x,y\in Q$ let $[x,y]_Q=\{b:x\le_Q b\le_Q y\}$, empty when
$x\not\le_Q y$. Call an arc \emph{successful} if its comparison
holds. On a successful arc, $[x,y]_Q$ is its interval, where $x$ is
the transported tail spin and $y$ the head spin. We refer to the gain
digraph $D$ as the \emph{input} and to $Q$ as the \emph{target}.
The simplest form of our interval polynomial is
\begin{equation}\label{eq:I}
 I_{D,Q}(u)=\sum_{a:V\to Q}
            u^{\sum_{vw\in E}|[a_v g_{vw},a_w]_Q|}.
\end{equation}
At $u=0$ it counts assignments with no successful arcs, with the
convention $0^0=1$. At $u=2$ it counts assignments
together with a choice of a subset of each successful interval,
because $2^{|[x,y]_Q|}$ counts the subsets. We ask how small a target
can distinguish all inputs on at most a given number of vertices, and
how much larger it must be to keep avoidance roots away from zero.
Figure~\ref{fig:fork} explains why these questions interact.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\title/\val/\idx in {0/Outward/{8\,,\,132}/0,4.9/Inward/{6\,,\,114}/1}{
\begin{scope}[xshift=\x cm]
\node[pt] (a) at (-1.13,0) {$a$};
\node[pt] (b) at (0,1.05) {$b$};
\node[pt] (c) at (1.13,0) {$c$};
\ifnum\idx=0
\draw[ar] (b)--(a);\draw[ar] (b)--(c);
\else
\draw[ar] (a)--(b);\draw[ar] (c)--(b);
\fi
\node at (0,-.7) {\mini{\title}};
\node at (0,-1.18) {$\big(\val\big)$};
\end{scope}}
\begin{scope}[xshift=9.7cm]
\node[pinpt] (o) at (0,0) {$0$};
\node[pinpt] (u) at (-.93,1.05) {$1$};
\node[pinpt] (v) at (.93,1.05) {$2$};
\draw[draw=rust,line width=.9pt] (o)--(u) (o)--(v);
\node at (0,-.7) {\mini{Spin poset $Q$}};
\node at (0,-1.18) {$0<1,\ 0<2$};
\end{scope}
\end{tikzpicture}
\caption{Identity gains on two orientations of a path. Below each
orientation we give $\big(I_{D,Q}(0),I_{D,Q}(2)\big)$ for the
three-element order at right.}\label{fig:fork}
\end{figure}
The figure shows what order contributes. Take identity
gains and the three-element target at the right of the figure, and
put $K_u(x,y)=u^{|[x,y]_Q|}$. In the outward orientation both arcs
leave the middle vertex. Summing over the spins at its two neighbors
gives, for each spin $y$ at the middle vertex, the square of the row
sum $\sum_xK_u(y,x)$. In the inward orientation both arcs enter the
middle vertex, and the same computation gives the square of the
column sum $\sum_xK_u(x,y)$. So the two polynomials are
\[
 \sum_y\Big(\sum_xK_u(y,x)\Big)^2
 \qquad\text{and}\qquad
 \sum_y\Big(\sum_xK_u(x,y)\Big)^2 .
\]
At $u=2$ the row sums are $10,4,4$ and the column sums are $4,7,7$.
At $u=0$ they are $0,2,2$ and $2,1,1$. An antichain cannot
distinguish these two orientations at any value of $u$, because its
matrix $K_u$ is symmetric. Thus any target that
recovers both inputs must have a strict pair, that is, two spins
$x<y$. We will see that just one strict pair forces small positive
roots on larger graphs. Order helps reconstruction and works against
root control.

\subsection{Results and organization}
Throughout, inputs are acyclic orientations of finite simple graphs
with gains in a fixed finite group $\Gamma$, possibly noncommutative.
A \emph{switch} is an independent change of group coordinates at each
vertex, and two inputs count as the same when a direction-preserving
isomorphism and a switch relate them.
Section~\ref{sec:model} defines the full polynomial.
It permits weakly increasing levels and counts successes only
between vertices of the same level. It also separates a
common weight $t$ for each success from the interval weight $u$
in~\eqref{eq:I}.

\head{Reconstruction}
An arc is a \emph{balanced shortcut} if another directed path has
the same ends and the same gain. Call an input \emph{reduced} if it
has none. Theorems~\ref{thm:table} and~\ref{thm:bad} describe
the information in the common weight $t$ and show exactly where a
general recovery guarantee fails. Theorem~\ref{thm:table} fixes the
group and a bound $N$ on the number of vertices. It says that the
weak polynomials, those taken with the comparison $\le_Q$,
determine exactly a table of invariants when they are computed for
all targets. For each reduced gain digraph $F$, up to switching and
isomorphism, the table counts the reduced arc sets of type $F$ in the
input, grouped by the number of arcs that they force to succeed.
It suffices to use free targets, those on which the group acts
freely, with at most $N$ orbits. The same table determines the strict
polynomials, those taken with $<_Q$. On reduced
inputs even the family $I_{D,Q}(0)$ suffices to recover the input.
One shortcut can destroy this. Theorem~\ref{thm:bad} gives two
connected, nonisomorphic acyclic digraphs on 25 vertices with
identity gains and exactly one balanced shortcut each, whose
polynomials agree for every target, and for every nontrivial group
two inequivalent gain assignments with this agreement on a single
rigid 20-vertex digraph.

The interval weight restores recovery. Theorem~\ref{th:scalar} shows
that for every $N$ there is a free $\Gamma$-poset $X$ of size
polynomial in $N$ and $|\Gamma|$ for which the integer $I_{D,X}(2)$
determines all inputs on at most $N$ vertices. It includes
disconnected inputs and isolates. The proof gives a randomized
construction of the target.

\head{Positivity and roots}
Roots concern the avoidance polynomials. Take $k$ disjoint copies of
the spin set, so that a color is a spin together with its copy. Take $z$, the
total number of colors, as the variable. For a connected input, count the color
assignments with no successful arc, remove a forced factor of $z$,
and choose the sign so that the constant coefficient is positive. We
study two normalized polynomials in this way and call them the two
\emph{models}. The first, $C$, is ordinary avoidance. The second,
$F$, is the evaluation at minus one level, a formal specialization of
the polynomial of Section~\ref{sec:model} in which only arc subsets
meeting every directed cut survive. Here a directed cut is the set
of arcs that cross a nontrivial bipartition of the vertices all in
one direction.
For each model, Theorem~\ref{th:ordered} characterizes the targets
with a common interval $(0,1)$ free of roots. It exists precisely for
antichains whose point stabilizers, that is, the subgroups fixing a
given spin, form a chain, with each successive
class of spins at least as large as all smaller classes together. For
every other target positive roots approach zero.

Theorem~\ref{th:rate} makes this quantitative for a fixed target as
the number $N$ of vertices grows. If the antichain satisfies both
conditions, the nearest positive root stays away from zero. If it has
a single smallest stabilizer but fails the size condition, the root
decays like $1/N$. If it has several smallest stabilizers, or if the
target contains a strict pair, the root decays exponentially in $N$.
The nearest complex root behaves differently: in the first case it is
of order $1/N$. All these rates already occur on bipartite cacti of
maximum degree three in which no arc admits another directed path
with the same ends. A cactus is a graph in which no edge belongs to
two distinct simple cycles.

The degree bound matters. Three is the smallest bound on the maximum
degree that guarantees exponential decay for every fixed target with a
strict pair. In maximum degree two the answer depends on how the
comparability components of the target, the components of the graph
on the spins joining comparable pairs, count maps of oriented paths.
Appendix~\ref{app:two} gives the criterion. Seven spins are
necessary and sufficient for an example with exponential decay in
maximum degree two.

One consequence concerns the total chromatic polynomial
$\widetilde\chi_\Phi$ of Berthom\'e et al.~\cite{Total}.
Give a fraction $\alpha$ of the colors trivial action and the
others regular action. For a nontrivial group the polynomials
$\widetilde\chi_\Phi(z,\alpha z)$ have a common interval $(0,1)$ free
of roots exactly when $\alpha=0$ or $\alpha\ge1/2$. For
$0<\alpha<1/2$ positive roots approach zero. Section~\ref{sec:rays}
proves this for real $\alpha$ and gives an explicit family.

\head{Reversal and the cost of detecting direction}
Order enters once more through reversal. Let $D\op$ reverse
each arc of $D$ and invert its gain. Call $Q$ \emph{equivariantly
self-dual} if it carries an order-reversing bijection that commutes
with the action of $\Gamma$. Theorem~\ref{th:dual} proves that the
polynomials agree on $D$ and $D\op$ for every input precisely in this
case, and that for the scalar $I_{D,Q}$ it is enough to test any one
value $u\ge0$ other than $1$ on connected bipartite inputs. Every
antichain is equivariantly self-dual. Hence every target that detects
reversal has a strict pair, and by Theorem~\ref{th:rate} the positive
roots of its avoidance polynomials approach zero exponentially fast,
even on inputs with no alternate directed path for any arc.
Proposition~\ref{prop:uniform} makes this explicit when the target is
allowed to change with the input.

This is where reconstruction and roots meet. Every single target that
reconstructs all inputs up to some bound $N_0\ge3$ distinguishes the
two orientations in Figure~\ref{fig:fork}, so it detects reversal and
its positive roots approach zero. Theorem~\ref{th:range} lets the
target grow with $N$ and imposes both requirements at once: it must
reconstruct all inputs on at most $N$ vertices, and for every
connected input in that range both of its normalized polynomials must
have no zero in a fixed disk $|z|\le R$ and strictly positive
coefficients after a shift by $R$. By Theorem~\ref{th:range}, imposing a fixed positive
interval free of roots on top of reconstruction increases the minimum
target size from at most polynomial to exponential in $N$. Conversely,
for fixed group and radius $R>0$, $(1+o(1))R2^N$ points suffice for a
closed disk and strict coefficient positivity in both models. Among
ordered-row extensions of a spin poset, this is the asymptotic
minimum. Such a target consists of rows of points of equal size, each
row lying below the next, and it must satisfy two size conditions in
Section~\ref{sec:range}. A single directed path gives the matching
lower bound.
The optimal base for unrestricted targets remains open.

\subsection{Earlier work}
Our starting point is Zaslavsky's theory of totally frustrated states
of gain graphs. His fixed-set formula and weighted expansion
\cite[Theorems 3.6 and 5.1]{Z} correspond to a target that is an
antichain. In the lattice-ordered setting of Forge and
Zaslavsky \cite[\S2.3]{FZ} the order is on the gain group. Here the
order is on the spins. The regular cover that we use to carry the
gains has a precedent in White's treatment of group-invariant graphs
\cite{White}. Position reciprocity uses classical order-polynomial
reciprocity \cite{Sta} and the weighted digraph identity of Awan and
Bernardi \cite[Theorem 6.6]{AB}.

Counting homomorphisms into all targets is a classical isomorphism
test \cite{Lov,AKW}. Garijo, Goodall and Ne\v{s}et\v{r}il \cite{GGN}
determine for which edge-weighted targets the homomorphism functions
still distinguish graphs. Here every arc uses the same test and the same
weight, an order comparison of the transported spin. Our construction in Section~\ref{sec:obstruction} uses
attachment symmetry in the spirit of
Tutte's rotors \cite{CLP}. Its extra ingredient is a state-dependent
permutation that preserves the level constraints. For a different
approach to distinguishing gain assignments by spectral data,
see Cavaleri and Donno \cite{CD}.

The four-root permutation argument in Section~\ref{sec:obstruction}
is related to the construction for quasisymmetric $B$-functions
in the frame construction of~\cite[Section 2, Lemma 1]{Comp}. Here the proof must also
preserve weak level constraints and work in the presence of gains.
We give it in full. The interval tests in Appendix~\ref{app:small}
find the smallest targets that separate the two examples.

Single targets for a prescribed order also occur in the study of
homomorphism queries. Kolaitis and Wu give one for graphs and
ten Cate, Kolaitis and Kristj\'ansson give one for relational
structures~\cite{Wu,TCK}. Section~\ref{sec:repair} explains
why the interval weights change the size of the target. Related
themes include universal graph series~\cite{M} and weighted target
identification~\cite{CG}. For positivity, the chain of
stabilizers leads to the characters in Voit's hypergroup
construction~\cite{Voit,KRS,Add}. We use their multiplication
properties in a forest expansion. The converse requires realizing
negative moments by gain graphs. Our comparison of counts on paths
is a special case of the big-O problem for weighted automata
\cite[Definition 2.3]{BigO}. We use the fact that reversing a path
transposes its matrix product to derive a criterion for small roots.
\sect{An ordered spin model}\label{sec:model}

An \emph{input} is an acyclic orientation of a finite simple graph
with gains in a finite group $\G$, which need not be commutative. We
write an input as $D=(V,E,g)$ with $n=|V|\ge1$. Each arc $uv$ carries
a gain $g_{uv}\in\G$. Reading an arc backwards gives the inverse gain,
$g_{vu}=g_{uv}^{-1}$, and along a directed path the gains are
multiplied in travel order. A \emph{spin poset} is a nonempty finite
poset $Q$ with a right $\G$-action by order automorphisms. Thus
$(ag)h=a(gh)$, and $x\le_Q y$ implies $xg\le_Q yg$. We call the
elements of $Q$ \emph{spins}. In its role as the range of the
assignments below, a spin poset is called a \emph{target}. The action
is \emph{free} if $ag=a$ implies $g=1$ for every $a$. An equivariant
map $\varphi$ satisfies $\varphi(ag)=\varphi(a)g$. Each orbit is an
antichain, since iterating a strict inequality $a<ag$ would give
$a<ag<ag^2<\cdots$, a strict cycle. In particular a finite chain has
only the trivial action.

Write $[m]=\{1,\ldots,m\}$. For $x,y\in Q$ let
$[x,y]_Q=\{b\in Q:x\le_Q b\le_Q y\}$, empty when $x\not\le_Q y$. In
$Q[m]$ replace each spin by a chain of $m$ positions, so that
\[
 (a,i)\le (b,j)\quad\Longleftrightarrow\quad
 a<_Q b\ \ \text{or}\ \ (a=b\text{ and }i\le j).
\]
The palette $kQ[m]$ consists of $k$ disjoint copies of $Q[m]$,
with different copies incomparable. An element of the palette is a
\emph{color}. We write it as $(c,a,i)$, where $c$ is the copy, $a$ the
\emph{base spin} and $i$ the position. Gains act only on the base
spin, so $(c,a,i)g=(c,ag,i)$. A vertex receives a level $f_v\in[\ell]$
and a color $b_v=(c_v,a_v,i_v)\in kQ[m]$. Levels satisfy $f_u\le f_v$
along every arc $uv$. For $\Dia\in\{\le,<\}$ define the successful set by
\[
 T^\Dia(f,b)=\{uv\in E:f_u=f_v,\ b_u g_{uv}\ \Dia\ b_v\}.
\]
The comparison $\Dia=\le$ is called \emph{weak} and $\Dia=<$ is called
\emph{strict}. An arc in $T^\Dia(f,b)$ \emph{succeeds}: its ends share
a level, and the color $b_u g_{uv}$ transported along the arc stands
in the relation $\Dia$ to the head color $b_v$.

Give each success a common weight $t$ and one factor $u$ per
element of its closed interval in the \emph{base} poset $Q$.
This interval includes both endpoints for either comparison.
We use \emph{SAF polynomials} as a name for this family.

\begin{equation}\label{eq:refine}
 \Wh^\Dia_{D,Q}(\ell,k,m;t,u)
  =\sum_{f,b}t^{|T^\Dia(f,b)|}
    u^{\displaystyle\sum_{vw\in T^\Dia(f,b)}|[a_v g_{vw},a_w]_Q|}.
\end{equation}
At $u=1$ the common-weight polynomial is
\begin{equation}\label{eq:def}
 \saf^\Dia_{D,Q}(\ell,k,m;t)
 =\Wh^\Dia_{D,Q}(\ell,k,m;t,1)=\sum_{f,b}t^{|T^\Dia(f,b)|}.
\end{equation}
In particular, $I_{D,Q}(u)=\Wh^\le_{D,Q}(1,1,1;1,u)$.
A successful arc has a nonempty interval, so its weight is divisible
by $tu$. Setting $t=0$ or $u=0$ therefore keeps exactly the
assignments with no successful arc, which is what we mean by
\emph{avoidance}.

The level condition holds on every arc, including those that fail.
The parameters have the following roles.

\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Parameter & What varies & Specialization\\
\midrule
$\ell$ & Weakly increasing outer levels & $\ell=1$ tests the entire graph\\
$k$ & Incomparable copies of the palette & $k=1$ removes the copy choice\\
$m$ & Positions within each base spin & $m=1$ uses the base order\\
$t$ & Common weight of each success & $t=0$ counts avoidance\\
$u$ & Weight per element of an interval & $u=1$ forgets interval sizes\\
\bottomrule
\end{tabular}
\end{center}

\noindent
For fixed levels, an arc can succeed only when its ends share a
level, so the sum over colors factors over the nonempty level sets.
To state the classical specializations, for a finite poset $P$ write
$\Om(P;x)$ and $\Om^\circ(P;x)$ for the weak and strict order
polynomials into $[x]$. They count the maps $P\to[x]$ that are
weakly, respectively strictly, increasing. We use the reciprocity law
$(-1)^{|P|}\Om(P;-x)=\Om^\circ(P;x)$ \cite{Sta}. Negative arguments
occur twice in this paper, at $m=-1$ in Proposition~\ref{prop:rec}
and at $\ell=-1$ in Section~\ref{sec:table}.

At $\ell=m=1$ with an antichain $Q$, a weak comparison succeeds only
when the transported spin equals the head spin. Weak avoidance is
then exactly the number of totally frustrated states on $k$ copies of
the given spin set. For a singleton this is the chromatic polynomial
at $k$. With a singleton and $\ell=k=1$, weak avoidance instead
requires strictly decreasing positions along every arc. Reversing the
position labels turns these into strictly increasing maps, so the
count is the strict order polynomial at $m$ of the \emph{reachability
poset} of $D$, in which $u<v$ precisely when a directed path leads
from $u$ to $v$.

\head{Switching}
A \emph{switch} is a map $\eta:V\to\G$; it changes $g_{uv}$ to
$\eta_u^{-1}g_{uv}\eta_v$. Replacing each base spin $a_v$ by $a_v\eta_v$
gives a bijection between the assignments for the two inputs. On every
arc $uv$ both sides of the test are then multiplied on the right by
the same element $\eta_v$, an order automorphism, so the test and the
interval size are unchanged. The bijection preserves both
\eqref{eq:refine} and \eqref{eq:def}. We call two inputs
\emph{equivalent} when a direction-preserving isomorphism, carrying
the gains with it, and a switch identify them. The group is fixed,
including the names of its elements. We call the input \emph{balanced}
if it switches to identity gains. This is equivalent to trivial gain
around each closed walk. For the converse, fix a root in each
component and choose a spanning tree: trivial gain around closed walks
makes the gain of the tree path from $v$ back to the root independent
of the tree, and these gains form a switch to identity gains.

\head{A small separation}
Take $\G=\zz/5\zz$, written additively. Consider a transitive
triangle whose two path arcs have gain $0$ and whose direct arc has
gain $h$, where $h=1$ or $2$. On any set of spins carrying this group
action, the two inputs agree in every equality count, that is, in the
number of assignments satisfying the equalities on any fixed edge set.
For a proper edge set, imposing the equalities leaves one free spin
per tree component. For all three edges it leaves a spin fixed by
$h$, and $1$ and $2$ generate the same subgroup and so have the same
fixed spins. Expansion in the selected equalities proves agreement even
with weights.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[pt] (a) at (0,0) {$a$};
\node[pt] (b) at (1.72,1.35) {$b$};
\node[pt] (c) at (3.44,0) {$c$};
\draw[ar] (a)--node[above left] {$0$}(b);
\draw[ar] (b)--node[above right] {$0$}(c);
\draw[hot] (a)--node[below,text=rust] {$h$}(c);
\begin{scope}[xshift=5.8cm,x=1.37cm]
\foreach \i in {0,...,4}{
 \coordinate (l\i) at (\i,0);\coordinate (u\i) at (\i,1.2);
 \draw[teal,line width=.9pt](l\i)--(u\i);}
\foreach \i/\j in {0/1,1/2,2/3,3/4}
 \draw[rust,line width=.95pt](l\i)--(u\j);
\draw[rust,line width=.95pt,rounded corners=5pt](l4)--(4.55,0)--(4.55,1.97)--(-.55,1.97)--(-.55,1.2)--(u0);
\foreach \i in {0,...,4}{
 \node[dot,label=below:{$L_{\i}$}] at(l\i){};
 \node[dot,label=above:{$U_{\i}$}] at(u\i){};}
\end{scope}
\end{tikzpicture}
\caption{A triangle and a spin poset with two orbits. Read the order
upward. Translation of subscripts preserves both sets of relations,
including the link from $L_4$ to $U_0$.}\label{fig:triangle}
\end{figure}

Now order these ten spins as in Figure~\ref{fig:triangle}, with
$L_i<U_i,U_{i+1}$ modulo five and no other strict relations, and set
$\ell=k=m=1$. Translation of subscripts is the action. The lower and
upper sets have sizes $1,3$ at each $L_i$ and $3,1$ at each $U_i$.
Each arc succeeds on 200 of the $1000$ triples of spins. A pair of
arcs with a common head or tail succeeds on 50, and the two path arcs
succeed on 30. For instance, the path count is the sum over the middle
spin of the product of its lower and upper set sizes, $5\cdot3+5\cdot3$.
For all three arcs to succeed we need $a\le b\le c$ and $a+h\le c$.
When $h=1$ the endpoints are $L_i,U_{i+1}$ and $b$ is either endpoint.
When $h=2$ there is no choice. Inclusion--exclusion over the three
arcs then gives the two weak polynomials
\[
 \begin{array}{c@{\qquad}l}
 h=1 &520+370t+100t^2+10t^3,\\
 h=2 &530+340t+130t^2 .
 \end{array}
\]
Neither direct arc is a balanced shortcut. The path gain differs from
both direct gains.

\head{Polynomiality and reciprocity}
Compress the occupied levels to consecutive integers in their original
order. Independently compress the copy indices and the positions used
anywhere. These operations preserve every test. A compressed assignment
using $i,j,r$ distinct levels, copies and positions respectively has
$\binom{\ell}{i}\binom{k}{j}\binom{m}{r}$ lifts. Summing proves that
\eqref{eq:refine} and \eqref{eq:def} are polynomial over $\mathbb Q$
of degree at most $n$ in each integer parameter, including zero by
continuation.

\begin{prop}[Position reciprocity]\label{prop:rec}
For every input,
\begin{equation}\label{eq:rec}
             (-1)^n\Sle(\ell,k,-m;t)=\Slt(\ell,k,m;t).
\end{equation}
The same identity holds for the interval polynomial,
\begin{equation}\label{eq:intervalrecip}
 (-1)^n\Wh^\le_{D,Q}(\ell,k,-m;t,u)
         =\Wh^<_{D,Q}(\ell,k,m;t,u).
\end{equation}
\end{prop}
\begin{proof}
Fix the levels, the copies and the base spins, and sum over the
positions. An arc whose ends are tied in level, lie in one copy and
have transported base spin strictly below the head spin succeeds for
every position choice. Its factor is $t$ in both polynomials. An arc
fails for every position choice if its ends differ in level or copy,
or if its transported base spin is not weakly below the head spin.
The only variable tests are therefore on arcs $J$ with tied levels,
equal copies and equal transported base spins. Write each weak factor
as $1+(t-1)\ind{i_u\le i_v}$. A selected set $A\subseteq J$ contributes
$(t-1)^{|A|}$ times the weak order polynomial of the reachability
poset of $(V,A)$, including its isolated vertices. That poset has
$n$ elements by acyclicity. Reciprocity changes every selected
inequality to a strict one, giving \eqref{eq:rec}.
In the refined sum, each variable test has singleton base interval,
so replace $t$ by $tu$ on those tests. All other interval factors
are constant in the positions. This proves~\eqref{eq:intervalrecip}.
\end{proof}
This is also the acyclic case of the weighted reciprocity of Awan and
Bernardi \cite[Theorem 6.6, (38)]{AB} applied after fixing the base
data. Evaluation at $\ell=-1$ will have a different effect.
\sect{Two orders and the information they retain}\label{sec:table}

To expand the weak polynomial in powers of $t-1$, select a set
$A\subseteq E$ of arcs and require every arc of $A$ to succeed. Such a
selected set imposes two conditions. Its endpoints must tie in level,
and the transported colors must be ordered. The two conditions are
counted separately. For levels we contract the selected arcs. For
spins we keep their endpoints distinct and record the gains in a
covering graph.

\head{The order for levels}
Identify the endpoints of every arc in $A$, retain all other arcs
and discard loops. Collapse the strongly connected components of
this quotient. Denote the reachability poset of the resulting acyclic
graph by $R_D(A)$. A level map weakly increasing on $D$ and constant
along $A$ is precisely a weak map $R_D(A)\to[\ell]$, since every
directed cycle forces equality.

\head{The order for spins}
Form a poset $P_A$ on $V\times\G$ by taking the order generated by
\begin{equation}\label{eq:lift}
           (u,g_{uv}h)<(v,h)
               \qquad (uv\in A,\ h\in\G).
\end{equation}
Call the pairs in \eqref{eq:lift} the \emph{lifted arcs} of $A$. A
directed cycle among them would project to one in $D$, so the
generating relation is acyclic. Right multiplication in the second
coordinate is a free action by order automorphisms. This is the
directed regular cover in right-action coordinates. Inverting the
group coordinate gives the usual cover edges $(x,u),(xg_{uv},v)$ as
in \cite[p.~61]{White}.

For a $\G$-poset $P$ let $H_m(P,Q)$ count weakly order-preserving
equivariant maps $P\to Q[m]$. Each such map out of $P_A$ has the form
$(v,h)\mapsto b'_v h$, with $b'_v\in Q[m]$; necessarily
$b'_v=\varphi(v,1)$. By \eqref{eq:lift} it is order-preserving
precisely when $b'_u g_{uv}\le b'_v$ on $A$. A selected arc also
forces its ends into the same copy. The copy index is therefore
constant on each component of the spanning undirected graph $(V,A)$,
and we write $c(A)$ for the number of components, including isolates.

\begin{prop}[Subset expansion]\label{prop:expand}
The weak polynomial has the expansion
\begin{equation}\label{eq:expand}
 \Sle(\ell,k,m;t)=\sum_{A\subseteq E}
 (t-1)^{|A|} k^{c(A)}\Om(R_D(A);\ell)\,H_m(P_A,Q).
\end{equation}
\end{prop}
\begin{proof}
Expand each arc weight as one plus $t-1$ times its success indicator.
For a selected set $A$, the level condition says that the level map is
weakly increasing on $D$ and constant on $A$, which gives the order
polynomial above. Copies must be constant on each of the $c(A)$
components, a factor $k^{c(A)}$. For fixed levels and copies, the
remaining tests on the spins are those of the equivariant maps.
\end{proof}

Take $A$ to be the long arc alone in a transitive triangle.
Contracting it leaves a strongly connected quotient, so $R_D(A)$ has
one element, while $c(A)=2$ because the middle vertex is isolated in
$(V,A)$. This illustrates why the two counts in \eqref{eq:expand}
must be kept separate. For $m=1$ and an antichain $Q$, order-preserving
means equality, so a map counted by $H_1$ is specified by one spin in
each component fixed by all gains of closed walks based at a chosen
root. Indeed the other spins are its transports along paths, and the
fixed-point condition is precisely path independence. This recovers
the fixed-set expression of \cite[Theorem 3.6]{Z}.

\subsection{Which arcs can be removed?}

Call $uv\in A$ a \emph{balanced shortcut in $A$} if $A$ contains
a directed path of length at least two from $u$ to $v$ with product
$g_{uv}$. A spanning arc set $B$ is \emph{reduced} if it has no such
arc. For reduced $B$ let
\[
 T_D(B)=\{uv\in E\setminus B:
      \text{a directed path in }B\text{ from }u\text{ to }v
                        \text{ has gain }g_{uv}\},
 \qquad r_D(B)=|T_D(B)|.
\]
We call the arcs in $T_D(B)$ \emph{implied} by $B$. All subgraphs keep
the original vertex set. In particular isolates are part of their
isomorphism types.

\begin{lem}[Closure by paths]\label{lem:cover}
For each $A$ there is a unique reduced $B$ whose lifted arcs are
the covers of $P_A$. The sets giving this same labeled order are
precisely
\[
                         B\subseteq A'\subseteq B\cup T_D(B).
\]
Throughout this interval $c(A')$ and $R_D(A')$ are unchanged.
\end{lem}
\begin{proof}
A path of gain $g$ lifts, for each $h$, to a path from $(u,gh)$
to $(v,h)$. Conversely every lifted path has this form. A generator
in \eqref{eq:lift} fails to be a cover exactly when it comes from a
balanced shortcut in $A$. Hence the covers of $P_A$ are the lifted
arcs of the arcs of $A$ that are not balanced shortcuts in $A$. This
set $B$ is reduced, since a path witnessing a shortcut in $B$ would
also lie in $A$.

Covers are unions of entire arc orbits. They generate the finite poset
and uniquely specify $B$. Any further generator must already be
implied by these covers, which gives the stated interval. Conversely,
each arc of $T_D(B)$ is implied by the covers, so it may be added to
or removed from $B$ without changing the labeled order. The extra arcs
lie within components of $B$, so they do not affect either the
component partition or the quotient for levels.
\end{proof}

The orbits of the $\G$-action on $P_B$ are the vertex orbits, one for
each vertex of $B$. Thus the equivariant isomorphism type of $P_B$
determines the switching class $[B]$ of the reduced gain digraph.
Choose representatives $p_u$ of these orbits. In a cover orbit from
$u$ to $v$, the unique cover ending at $p_v$ starts at $p_u g$ for a
unique $g$. Replacing $p_u$ by $p_u\eta_u$ reads the new gain
$\eta_u^{-1}g\eta_v$. Conversely a switch is just this change of
coordinates in the lift.

Summing \eqref{eq:expand} over each interval in Lemma~\ref{lem:cover}
gives
\begin{equation}\label{eq:group}
 \Sle(\ell,k,m;t)=
 \sum_{B\ {\rm reduced}}(t-1)^{|B|}t^{r_D(B)}
 k^{c(B)}\Om(R_D(B);\ell)\,H_m(P_B,Q).
\end{equation}
Indeed, summing $(t-1)^{|B|+|S|}$ over $S\subseteq T_D(B)$ gives
$(t-1)^{|B|}t^{r_D(B)}$. The factor $t^{r_D(B)}$ counts the effect of
implied arcs. At avoidance only reduced $B$ with $r_D(B)=0$ remain.

\subsection{An exact description}

For each reduced switching class $F$ and integer $j\ge0$ put
\begin{equation}\label{eq:table}
 M_{F,j}(\ell)=
 \sum_{\substack{B\subseteq E\ {\rm reduced}\\{[B]}=F,\ r_D(B)=j}}
                          \Om(R_D(B);\ell).
\end{equation}
Here $[B]=F$ means that $B$ lies in the switching class $F$. The sum
pools all occurrences of $F$ with exactly $j$ implied arcs.

\begin{main}[Information in the common weight]\label{thm:table}
Fix $\G$ and an upper bound $N$ on the number of vertices. The weak
polynomials over all spin posets determine exactly the table
\eqref{eq:table}. To recover the table it suffices to set $k=m=1$
and use targets with free action and at most $N$ orbits. The same
table determines all strict polynomials. At one level the table
reduces to the multiplicities of pairs $([B],r_D(B))$.
\end{main}
\begin{proof}
Given the table, \eqref{eq:group} reconstructs the weak polynomials
and Proposition~\ref{prop:rec} the strict ones. For the inverse we
give the finite matrix argument, a version of the homomorphism-count
method \cite[\S5.5]{Lov}. See also \cite[Theorem 2]{AKW} for the
classical right-profile theorem of Chaudhuri and Vardi.

Choose one representative of each nonempty free $\G$-poset with at
most $N$ orbits. This is a finite list. On this list the square matrix
$(H_1(P,Q))_{P,Q}$ is invertible over $\mathbb Q$. To see this,
partition maps by their exact image, an invariant subset of $Q$ with
the induced order. The change from surjective to all counts is
triangular in target size with diagonal one. For the surjective matrix
order the list first by size. Surjections go only to a target of no
larger size. Within an equal-size block a surjection is a bijection,
which cannot decrease the number of strict comparable pairs in the
target. Equality of those numbers makes the inverse order-preserving
as well. Ordering each block by that number gives triangular diagonal
blocks with positive diagonal $|\Aut_\G(P)|$. This proves
invertibility.

Apply the inverse to the target counts in \eqref{eq:group} with
$k=m=1$. Each nonempty reduced $B$ contributes its lifted poset $P_B$,
which is on the list. Reduced sets with different switching classes
have nonisomorphic lifted posets, by the orbit argument above, and all
sets of one class have the same number of arcs. If $F$ has $b$ arcs,
its recovered coefficient is
\[
                   (t-1)^b\sum_{j\ge0} t^j M_{F,j}(\ell).
\]
Divide by $(t-1)^b$ and read the coefficients. Finally,
$\Om(R;1)=1$ for every finite poset $R$.
\end{proof}

\begin{cor}[Recovery without shortcuts]\label{cor:recover}
On the class of reduced gain digraphs the numbers
$\Sle(1,1,1;0)$ over the free targets of Theorem~\ref{thm:table}
determine $D$ up to switching and directed isomorphism.
\end{cor}
\begin{proof}
At $t=0$ only the term $j=0$ survives, so the same inverse gives
$(-1)^bM_{F,0}(1)$ for each type. When $E$ is reduced, $B=E$ occurs,
has no implied arcs, and is the unique surviving spanning set with the
largest number of arcs.
\end{proof}

\subsection{The negative level evaluation}

Assume $D$ is connected, meaning that its underlying graph is
connected. A \emph{directed cut} is the set of all arcs crossing
a nontrivial vertex bipartition when they all point to the same
side. A \emph{dijoin} is a set meeting every directed cut. We allow
the empty dijoin for one vertex.

\begin{lem}\label{lem:cut}
For connected $D$,
\[
 \Om(R_D(A);-1)=
 \begin{cases}
 -1&\text{if }A\text{ is a dijoin of }D,\\
 0&\text{otherwise.}
 \end{cases}
\]
\end{lem}
\begin{proof}
By order reciprocity, the evaluation vanishes if there is any strict
relation in the quotient. A connected quotient without strict
relations is a point. So the value is $-1$ exactly when the quotient
is strongly connected. A cut missed by $A$ survives contraction and
prevents strong connectivity. Conversely, if the contracted digraph
has several strong components, a source component has a nonempty
outgoing cut. Lifting it gives a directed cut missed by $A$.
\end{proof}

Consequently $-M_{F,0}(-1)$ counts the reduced spanning dijoins of
type $F$ with no implied arcs. This is the link between
reconstruction and signs. At $t=0,\ell=-1$ the very same table
keeps only these terms. In Section~\ref{sec:positive} we reorganize
them by first fixing the base spins.

\head{Reading the table on a triangle}
Take the triangle of Figure~\ref{fig:triangle} with all gains now
equal to the identity. Write $a,b$ for the successive path arcs
and $c$ for the direct arc. Of the eight arc sets only the full set
is not reduced, since the path $a,b$ forces $c$. The seven reduced
sets give five entries. Recall that $R_D(B)$ is formed after
contracting the arcs of $B$.
\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llccl@{}}
\toprule
Reduced type $F$ & Sets $B$ & $j$ & $c(B)$ & $M_{F,j}(\ell)$\\
\midrule
Three isolates & $\varnothing$ & 0 & 3 & $\binom{\ell+2}{3}$\\
One arc and an isolate & $\{a\},\{b\},\{c\}$ & 0 & 2 &
 $2\binom{\ell+1}{2}+\ell$\\
Two arcs from one tail & $\{a,c\}$ & 0 & 1 & $\ell$\\
Two arcs into one head & $\{b,c\}$ & 0 & 1 & $\ell$\\
Directed path & $\{a,b\}$ & 1 & 1 & $\ell$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The path implies $c$, so the last row accounts for both the path
and the full triangle in \eqref{eq:expand}. At $t=0$ this row
disappears. At $\ell=-1$ only $\{c\}$ survives among the single
arcs, by Lemma~\ref{lem:cut}, and the two forks also survive. With
one base spin every $H_1(P_B,Q)$ equals one, and \eqref{eq:group}
gives $\saf^\le_{D,\{*\}}(-1,k,1;0)=k^2-2k$. Hence
\[
           (-1)^3\saf^\le_{D,\{*\}}(-1,k,1;0)=2k-k^2.
\]
After dividing by $k$ and setting $k=1-X$ the result is $1+X$.
Section~\ref{sec:links} explains why this change of variable gives
nonnegative coefficients for every connected balanced input with
an antichain of spins.
\sect{Why a single shortcut can matter}\label{sec:obstruction}

\begin{main}[One balanced shortcut]\label{thm:bad}
There are two connected, nonisomorphic acyclic digraphs on 25 vertices
with identity gains and exactly one balanced shortcut each, whose
polynomials \eqref{eq:def} agree for every spin poset, both comparisons
and all parameters. For every nontrivial finite $\G$ there are also
two inequivalent gain assignments with this agreement on one connected
20-vertex acyclic digraph with trivial directed automorphism group.
Each assignment has exactly one balanced shortcut.
\end{main}

The construction uses the even permutations of four vertices,
as in~\cite[Section 2, Lemma 1]{Comp}, whose frame realizes $A_4$ on
its roots. Here we use even extensions on the frame roots $V_i$ and
prove the separate attachment identity for ordered spins and gains.
We first prove a local
identity, then give two frames to which it applies. Four extra
vertices $V_i$ let us handle levels above both terminals.

\subsection{The four roots}

Use four roots $U_0,U_1,U_2,U_3$, four vertices $V_0,V_1,V_2,V_3$
and two terminals $A,B$. Put in all arcs $U_i\to V_j$ with $i\ne j$.
Attach the terminals by
\begin{equation}\label{eq:pins}
       U_1,U_3\to A,\qquad U_2,U_3\to B,\qquad A\to B.
\end{equation}
All these gains are the identity. The arcs displayed in
\eqref{eq:pins} form the \emph{first attachment}. The remaining graph,
called the frame, meets this part only in the four $V_i$. Assume each
even permutation of the four $V_i$ has a gain-preserving extension to
the frame. Fix one such extension for each even permutation.
The \emph{second attachment} applies $\pi=(1\,2)$ to the subscripts
in \eqref{eq:pins} alone. Its terminal arcs are $U_2,U_3\to A$,
$U_1,U_3\to B$ and $A\to B$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.28cm,y=.94cm,font=\small]
\foreach \i in {0,...,3}{
 \node[pt] (u\i) at (0,-\i) {$U_{\i}$};
 \node[pt] (v\i) at (2.65,-\i) {$V_{\i}$};
 \draw[rulegray,densely dashed] (u\i)--(v\i);}
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
 \ifnum\i=\j\else\draw[ar,line width=.58pt,draw=teal](u\i)--(v\j);\fi}}
\node at (1.325,.64) {\mini{Links to the frame}};
\begin{scope}[xshift=6.35cm]
\foreach \i in {0,...,3}\node[pt] (r\i) at (0,-\i) {$U_{\i}$};
\node[pinpt] (a) at (2,-.95) {$A$};
\node[pinpt] (b) at (3.85,-2.25) {$B$};
\draw[ar](r1)--(a);
\draw[ar](r2)--(b);
\draw[ar](r3)--(a);
\draw[hot](a)--(b);
\draw[hot](r3) to[bend right=16] (b);
\node at (1.925,.64) {\mini{Terminal attachment}};
\end{scope}
\end{tikzpicture}
\caption{The two panels share their four roots. Dashed pairs on
the left are absent. On the right $U_3B$ duplicates the gain of
$U_3AB$. The second attachment interchanges the roles of $U_1,U_2$
on the right alone.}\label{fig:roots}
\end{figure}
\begin{lem}[Attachment identity]\label{lem:local}
The two attachments have the same polynomial \eqref{eq:def} for all
parameters and both comparisons. The bijection preserves the multiset
of full vertex states $(f_v,b_v)$. It leaves unchanged the state of
any frame vertex fixed by the chosen extensions.
\end{lem}
\begin{proof}
A state here includes its level. Start with an assignment for the
first attachment and write $\alpha=f_A\le\beta=f_B$. The second
attachment differs from the first only in that roots $1$ and $2$ have
exchanged their terminal sets. Carrying the state of each root $U_i$
to $U_{\pi(i)}$ would preserve every terminal test, but $\pi$ is odd
and need not extend to the frame. In two of the four cases below we
therefore use a transposition $\tau$ on root indices. We carry the
root states by the even permutation $\sigma=\pi\tau$, with $\tau$
applied first, and the frame states by the fixed extension of
$\sigma$, leaving the terminals fixed. This preserves all tests
outside \eqref{eq:pins}. Relative to the second attachment it
interchanges just the two root roles selected by $\tau$. The other two
cases are direct interchanges that move neither the frame nor the
terminal levels.

\smallskip
\noindent\emph{Different terminal levels.}
If $\alpha<\beta$, use $\tau=(1\,3)$. The two roots feeding $A$
have levels at most $\alpha$. Either one can take the extra arc to
$B$, which is strictly increasing in level and cannot succeed. The
test against $B$ that disappears failed for the same reason. Their
tests against $A$ are merely interchanged.

\smallskip
\noindent\emph{Tied levels and equal or incomparable terminal colors.}
If $\alpha=\beta$ and the colors are equal or incomparable, exchange
the terminal states only. The test on $AB$ is unchanged. The two
single attachments now see exactly their former colors and the two
tests from $U_3$ exchange roles.

\smallskip
\noindent\emph{Tied levels, distinct comparable colors and a high root.}
If $f_{U_0}>\alpha=\beta$, interchange the states at $U_1,U_2$
only. Every $V_j$ with $j\ne0$ has level at least $f_{U_0}$, because
$U_0$ points to it. Thus any arc from $U_1,U_2,U_3$ to such a vertex
is strictly increasing in level, before and after the interchange.
The remaining vertex $V_0$ receives an arc from each of these three
roots, so its tests are permuted. The terminal tests now agree
individually.

\smallskip
\noindent\emph{Tied levels, distinct comparable colors and no high root.}
Every root now has level at most $\alpha$. Record at each root the
pair of success indicators for hypothetical identity arcs to $A$ and
$B$, and call this pair its row. For comparable terminal colors the
two sets of successful colors are nested, for either comparison. A
lower level gives $(0,0)$. There are therefore at most three rows
among four roots. Let $\tau$ interchange the lexicographically first
equal pair of rows. Apply $\sigma$ as above. Exchanging equal rows
preserves all tests and level conditions at the terminals.

\smallskip
Each case can be recognized in the image, so the map can be undone.
In the last case, first undo $\pi$ on the ordered tuple of root
states. The tuple of rows is the original one, since $\tau$ exchanged
equal rows. This recovers $\tau$ and hence the inverse of the chosen
frame permutation. For unequal levels $\tau$ was fixed in advance.
The two other interchanges are their own inverses. All operations
permute full states, as claimed.
\end{proof}

\subsection{Two frames}

Write $ij$ for the unordered pair $\{i,j\}$ and partition the six
pairs into three perfect matchings
\[
           M_0=\{01,23\},\qquad M_1=\{02,13\},\qquad
           M_2=\{03,12\}.
\]
Indices on matchings and on three additional sources $C_a$ are
taken modulo three. A permutation of the four indices induces a
permutation $\rho$ of the three matchings of the same parity.
Indeed a transposition fixes one matching and exchanges the others.
The even permutations of the three matchings are exactly the rotations
of their cyclic order.

\begin{proof}[Proof of Theorem~\ref{thm:bad}]
\emph{Identity gains.}
For each $ij\in M_a$ introduce two sinks $X_{ij},Y_{ij}$ with the
following parent sets, all gains being the identity.
\[
 \begin{array}{c|l}
 X_{ij}& V_i,V_j,C_a\\
 Y_{ij}& V_i,V_j,C_a,C_{a+1}
 \end{array}
\]
Every even permutation of the $V_i$ extends by the induced rotation
on the $C_a$, sending $C_a$ to $C_{\rho(a)}$, and by the induced map
on the pairs. Conversely, let an automorphism of the frame realize a
permutation of the $V_i$. The $X_{ij}$ force the action on the $C_a$,
since each must go to the sink with the same two $V$-parents. The
$Y_{ij}$ then force $\rho(a+1)=\rho(a)+1$. Thus only even
permutations extend.

Compare the two attachments with this same frame. They agree by
Lemma~\ref{lem:local}. Interchanging the names of $A$ and $B$ in
the second gives the first graph with just $AB$ reversed. To see
nonisomorphism use the original names in the two attachments.
The $V_i$ have indegree three and outdegree six. The only other
vertex having both positive indegree and positive outdegree is $A$,
whose unique child is $B$. The parents of the $V_i$ identify the
four roots. Their four distinct incidences with $A,B$ force $\pi$
on the roots, and the missing links force the same odd permutation
on the $V_i$. The frame forbids this permutation.

\smallskip
\noindent\emph{A fixed digraph with two gain assignments.}
Fix $h\in\G\setminus\{1\}$. Add a sink $W$ with all seven $V_i,C_a$
as parents. For each $ij\in M_a$ add a sink $P_{ij}$ with parents
\[
                        V_i,V_j,C_{a+1},C_{a-1}.
\]
Use the first attachment in both graphs. In the plus assignment
give gain $h$ to the arc from $C_{a+1}$ to $P_{ij}$, and in the
minus assignment give it to the arc from $C_{a-1}$ instead.
All remaining gains are the identity. Even permutations extend
within each assignment and fix $W$. Odd permutations exchange the
two assignments, since they reverse the cyclic order of the matchings.
Apply the attachment identity to the plus frame. Relabeling the
result simultaneously by $\pi$ on the roots and on the $V_i$, with
the induced frame relabeling, gives the minus assignment with its
original attachment.

Here the $V_i$ have indegree three and outdegree four. Again $A,B$
and the root set are intrinsic. The four terminal incidences fix
the roots individually, so the missing links fix the $V_i$.
The sink $W$ is unique of indegree seven. The pairs of $V$-parents
fix all $P_{ij}$, and the missing $C$-parent for each matching fixes
the $C_a$. The directed graph is rigid. The arcs with identity gain
in both assignments form a connected spanning graph. A switch between
the assignments would therefore be constant. Conjugation cannot
change the support of the nonidentity gains.

The two constructions have respectively $25$ vertices and $59$ arcs,
and $20$ vertices and $48$ arcs. They are connected and acyclic. The
only two-step paths with adjacent endpoints run from $U_3$ through
the earlier terminal to the later one, and no longer paths occur.
Thus there is exactly one balanced shortcut in each case.
\end{proof}

\subsection{Prescribing the holonomy group}

The \emph{holonomy group} at a vertex is the subgroup of gains of
closed walks based there, using inverse gains on backward steps.
Changing the root in a connected graph conjugates this subgroup.
The obstruction can persist even when this subgroup is all of $\G$.

\begin{cor}\label{cor:join}
Let $n\ge20$, $r=\lfloor n/20\rfloor$ and $\G$ be nontrivial.
A single rigid acyclic digraph of vertex connectivity $n-17$ admits
$2^r$ pairwise inequivalent assignments agreeing in \eqref{eq:def}
for every target and both comparisons. If $\G$ is generated by at most
$1+\binom r2$ elements, all these assignments can have full holonomy.
\end{cor}
\begin{proof}
Take $r$ ordered copies of the 20-vertex graph followed by $n-20r$
singleton parts. Join every earlier part to every later part by all
forward arcs. The gains across parts are identity except that the
arcs $W_iW_j$, $i<j$, may have arbitrary prescribed gains independent
of the signs. Here the sign of a block records which of the two
assignments it carries.

In one block the bijection preserves the state of $W_i$
and the multiset of all other states. Keep the states outside the
block fixed. Each external arc then tests one state of the block
against a fixed state, and each external level condition compares one
level of the block with a fixed level. Both depend only on the
multiset, except that the arcs $W_iW_j$ see the fixed state of $W_i$.
The bijection therefore preserves every external level condition and
the total number of external successes. We may therefore change each
sign independently.

Every topological ordering places each part in its prescribed interval
of positions. Thus automorphisms preserve the parts and rigidity
follows. Common identity arcs still connect the graph. The supports
of the nonidentity gains distinguish all sign choices. For full
holonomy take $h$ to be a nonidentity member of a generating set
and put the remaining generators on the available $W_iW_j$.
Each such gain, including $h$, is realized by a closed walk using
identity paths to and from the chosen arc.

For connectivity, each 20-vertex block stays connected after at most
two deletions. If $W$ survives it joins the remaining $V_i,C_a$,
and each $P_{ij}$ keeps a parent. If $W$ is deleted, the $V_i$ and
$P_{ij}$ form a subdivided $K_4$ that stays connected after one
further deletion, and each remaining $C_a$ has a surviving neighbor
there. Each surviving root keeps a $V$-neighbor. Each terminal has
two root neighbors and the other terminal, so the surviving terminals
also stay attached. Removing $U_1,U_3,B$ isolates $A$. In the join
any remaining vertices in two different parts connect the entire
remainder. A smallest cut therefore deletes all vertices outside
one block and three inside, giving $n-17$.
\end{proof}
\sect{Reconstructing from one integer}\label{sec:repair}

Once every arc on the witnessing path of a balanced shortcut
succeeds, the comparison on the shortcut itself is forced to succeed
as well. The number of spins in the shortcut interval can still depend
on both endpoints. We exploit this extra information by prescribing
interval lengths in a single target. Recall the
specialization~\eqref{eq:I}. For a spin poset $X$, put
\begin{equation}\label{eq:scalar}
 W(a)=\sum_{vw\in E}|[a_v g_{vw},a_w]_X|,\qquad
 I_{D,X}(2)=\sum_{a:V\to X}2^{W(a)} .
\end{equation}
Write $q=|\G|$. A \emph{free target} is a spin poset on which $\G$
acts freely.

\begin{main}[One polynomial-size target]\label{th:scalar}
For every finite group $\G$ and $N\ge2$ there exists a single
free $\G$-poset $X$ of size polynomial in $N,q$ such that
$I_{D,X}(2)$ determines every input on at most $N$ vertices
up to switching and directed isomorphism, including disconnected
inputs and isolated vertices. A randomized construction with integer
parameter $\lambda\ge1$ succeeds simultaneously on all pairs with
probability at least $1-2^{-\lambda}$. It takes polynomial time in
$N,q,\lambda$ given the group table. For fixed $\G,\lambda$ the
target has $O(N^{15})$ points.
\end{main}

\noindent
The scalar is a positive integer with at most
$1+N\log_2 |X|+\binom N2 |X|$ bits, since each interval has at most
$|X|$ elements. The exponent 15 is a coarse bound. We can build the
target at random in polynomial time. Efficient evaluation of the
integer, recovery of the input and deterministic construction remain
open.

\head{What the weights achieve}
Kolaitis and Wu give a single target for graphs of a prescribed
order~\cite[Theorem 5.38]{Wu}. For relational structures see
ten Cate, Kolaitis and Kristj\'ansson~\cite[Lemma D.1]{TCK}.
Target size is the essential distinction. Even with trivial gains, a
single ordinary unweighted homomorphism count from the original
digraph to a target on $x$ points has at most $x^N+1$ possible
values. The $2^{\binom N2}$ subsets of forward arcs give at least
$2^{\binom N2}/N!$ isomorphism classes. Hence $x\ge 2^{N/2-O(\log N)}$.
In Theorem~\ref{th:scalar} the weights are powers of two determined
by intervals of one polynomial-size order. Each vertex assignment
can then contribute much more than one.

\head{Why reciprocity enters}
The target contains one block of rows for each random test, and we
call such a test a trial. On a disconnected input, different
components are free to choose different blocks. We add an extra
block with $p-1$ rows for a suitable prime $p$. Its contribution
modulo $p$ is the product of a power of $q$ and an order polynomial
at $-1$. Reciprocity makes this value a unit. We can then cancel
common components and detect the smallest remaining ones by their
degrees.

\head{Why an interval test can do this}
Extra points between rows prescribe residues of interval lengths.
These points are also legal colors. We give them a symmetry that
eliminates their contributions modulo $p$ after we read the binary
digits of the exact integer. The lengths between the remaining points
still include all the extra points.

The argument uses multiplicities of exponents.
Appendix~\ref{app:support} gives a larger target for which only the
exponent support and the value at one are needed.
Appendix~\ref{app:small} determines the minimum separating target
sizes for two examples from Section~\ref{sec:obstruction}.

\subsection{The polynomial for one component}
Put $M=\binom N2$. By Bertrand's postulate choose a prime
$\max(N,q)<p\le2\max(N,q)$ and put $L=p-1$. A \emph{type}
$s=(i,k,g)$ consists of two rows $1\le i<k\le L$ and a gain $g\in\G$.
There are $d=q\binom L2$ types. We take connected components in the
underlying undirected graph.

For a connected input $C$ with at least one arc, define over $\FF_p$
\begin{equation}\label{eq:P}
 P_C(\mathbf z)=
 \sum_{\rho,h}\ \prod_{uv\in E(C)}
 z_{\rho(u),\rho(v),h_u g_{uv} h_v^{-1}} .
\end{equation}
Here $\rho:V(C)\to[L]$ increases strictly on each arc, and
$h:V(C)\to\G$ is arbitrary. The variable records an arc whose tail
and head lie on rows $\rho(u),\rho(v)$ and whose gain has been
switched by $h$. Equivalent components give the same polynomial by a
change of variables in the assignment sum. Each monomial has degree
$|E(C)|$.

\begin{lem}\label{le:max}
The polynomials $P_C$ for inequivalent connected inputs with
at most $N$ vertices and at least one arc are linearly independent
over $\FF_p$. For $b=|V(C)|$ we have $a_C=P_C(\mathbf 1)=(-q)^b\ne0$
in $\FF_p$.
\end{lem}
\begin{proof}
A monomial uses at most $b$ distinct row indices. A topological
ordering attains that number, since each vertex is incident to an
arc and $L\ge N$. At equality $\rho$ is injective. Reading each
variable as an arc on those row indices gives the input switched
by $\eta_v=h_v^{-1}$.

We must check that these monomials survive reduction modulo $p$. Fix
one such labeled output on $b$ rows. Each pair $(\rho,h)$ giving it
is a bijection to those rows and a switch. Conversely, every such
pair giving that output satisfies the row inequalities since its
arcs point forward. On identifying the two vertex sets, these pairs
form a coset of the stabilizer of the output in the permutation and
switch group $\G^b\rtimes S_b$. Their number divides $q^b b!$ and is
nonzero modulo $p$, because $p$ exceeds both $q$ and $b$.

In any purported linear relation, take a component type $C$ of
largest order with nonzero coefficient. Its monomial using $b$
distinct rows has nonzero coefficient and cannot come from a smaller
component or an inequivalent component of the same order. This rules
out the relation.

Let $P$ be the reachability poset of $C$, and $\Omega^\circ(P;x)$
its strict order polynomial. At all variables one, the count is
$q^b\Omega^\circ(P;p-1)$. Compressing the occupied rows expresses
the order polynomial as an integer combination of $\binom{x}{k}$,
$0\le k\le b$. Their denominators are invertible modulo $p$.
Thus we may replace $p-1$ by $-1$. Order reciprocity \cite{Sta}
gives $\Omega^\circ(P;-1)=(-1)^b\Omega(P;1)=(-1)^b$.
\end{proof}

\noindent
The value $a_C$ allows us to divide by the contribution of the
extra block, for every component at once. Choosing $N$ rows alone
would give no such guarantee.

\subsection{Separating products of component polynomials}\label{sec:trials}
A \emph{presentation} of order at most $N$ consists of a topological
numbering of at most $N$ vertices and, on each forward pair, either a
gain or the value absent. Those with at least one arc number at most
$H=N(q+1)^M$, since there are at most $N$ numberings and at most
$q+1$ choices per forward pair. Choose $r$ least with $r+1$ a power
of two and $r\ge 2\lceil\log_2 H\rceil+\lambda$. In particular
$r\ge M$. Take $S$ the smallest power of two at least $2M$. For
$0\le j<r$ and each type $s$, choose $w_{js}$ independently and
uniformly in $\{0,\ldots,S-1\}$. Put $u_{js}=(r+j)S+w_{js}$. The
trials are indexed by $j$, and their weights occupy the disjoint
intervals $[(r+j)S,(r+j+1)S)$.

Over $\FF_p[t]$ define
\begin{equation}\label{eq:Q}
 Q_C(t)=1+a_C^{-1}\sum_{j=0}^{r-1} P_C\big((t^{u_{js}})_s\big),
 \qquad Q_D(t)=\prod_C Q_C(t).
\end{equation}
The product includes every nontrivial component with multiplicity.
Write $D^+$ for the graph with isolates removed.

\begin{lem}\label{le:trial}
With probability at least $1-2^{-\lambda}$, $Q_D$ distinguishes
all pairs with inequivalent $D^+$ simultaneously.
\end{lem}
\begin{proof}
Fix two such inputs and suppose their polynomials $Q_D$ are equal.
Cancel common component factors, using their constant terms one and
the integral domain $\FF_p[t]$. Let $m$ be the smallest number of
arcs in any remaining component. For each remaining type $C$ let
$\delta_C$ be the difference of its multiplicities. Then
\[
 F(\mathbf z)=\sum_{|E(C)|=m}\delta_C a_C^{-1}P_C(\mathbf z)
\]
is nonzero by Lemma~\ref{le:max}, since $0<|\delta_C|\le N<p$ for
each type in this sum. It is homogeneous of degree $m\ge1$.

Compare the two remaining products in the window of degrees
\[
              m(r+j)S\ \le l <\ m(r+j+1)S .
\]
This window contains only the trial-$j$ contributions of components
with exactly $m$ arcs, together with overlap from earlier trials.
Indeed, two non-constant terms from different factors give degree at
least $2mrS$, outside every window. No later trial enters the window.
In the current trial any component with more than $m$ arcs starts at
degree at least $(m+1)(r+j)S\ge m(r+j+1)S$. Every term from a
current component with $m$ arcs lies inside. Earlier trials can
overlap.

Condition on all trials before $j$. Divide the difference in this
window by $t^{m(r+j)S}$. Equality requires
\[
                    F\big((t^{w_{js}})_s\big)+B_j(t)=0,
\]
where $B_j$ is fixed by the earlier trials. Over $\FF_p(t)$ the
polynomial $F(\mathbf z)+B_j(t)$ is nonzero of degree $m$ in
$\mathbf z$. The $S$ powers of the indeterminate $t$ are distinct.
The Schwartz--Zippel bound \cite{Sch,Zi} gives conditional
probability at most $m/S\le1/2$. Earlier window events depend only
on earlier trials. Successive conditioning gives at most $2^{-r}$ for
equality on this pair. A union bound gives $H^2 2^{-r}\le2^{-\lambda}$.
\end{proof}
\head{Why earlier trials matter}
For $r=31$ and $m=2$, the window for $j=16$ is $[94S,96S)$.
Three arcs in trial zero can also give degree $94S$ if their
three random weights sum to $S$. This earlier contribution
explains why the proof uses conditional probabilities.

\subsection{Prescribing lengths of intervals}
We now build the target $X$. Take $r+1$ mutually incomparable
blocks, one extra block indexed by $*$ and the $r$ trial blocks. Put
$u_{*s}=0$. Within a block the base points are $(i,h)\in[L]\times\G$,
and row $i$ is short for the $q$ points with first coordinate $i$.
All points in an earlier row lie below all points in a later row.
A row is an antichain. The strict pairs of base points in a block
split into orbits under the action, one for each $i<k$ and each
$g\in\G$:
\[
                      (i,gh)<(k,h),\qquad h\in\G
\]
Such an orbit has type $s=(i,k,g)$. The right action multiplies the
second coordinate. For each pair of type $s$ insert $v_{js}$
incomparable markers between its endpoints, called the lower and
upper anchors. Add only the two anchor inequalities per marker and
take transitive closure. Give each base point its row as rank and
each marker the rank of its lower row plus one half. Every
generating relation then increases the rank, which proves
acyclicity. Under the group action the markers of a pair move to
the markers of the image pair with the same index, so both anchors
are transported together. The resulting action is free.

\head{Two integers per interval}
Let $R_0$ and $R_1$ be the smallest powers of two strictly larger
than $M$ and $M(2rS-1)$, respectively. Put $R=R_0R_1$. Assign
a code to each strict base pair in block $j$, including $*$,
\begin{equation}\label{eq:code}
                      \code_{js}=1+R_0 u_{js}.
\end{equation}
Every pair of type $s$ in block $j$ receives this code. Since each
weight $u_{js}$ is less than $2rS$, any sum of at most $M$ codes is
less than $R$. Its remainder modulo $R_0$ counts summands and its
quotient is the sum of their weights $u_{js}$.

\head{Choosing the width}
Put $T=(r+1)q(L+d pR)$. Choose the smallest power of two $B$ such
that
\begin{equation}\label{eq:width}
                  2^B>(BT)^N 2^{3M}.
\end{equation}
This width is polynomial. For example $B$ at least
$\max(16,16N^2,4N\log_2 T,12M)$ suffices, since
$\log_2 B\le\sqrt B$ for $B\ge16$.

\begin{lem}\label{le:markers}
We can choose all $v_{js}$ divisible by $p$ and less than $pBR$
so that each strict base interval of type $s$ in block $j$ has length
congruent to $B\code_{js}$ modulo $BR$. The size of $X$ is at
most $BT$, and $|X|\equiv(r+1)Lq\ne0\pmod p$.
\end{lem}
\begin{proof}
Work in one block and consider the interval between the endpoints
of a pair of type $s=(i,k,g)$. It contains $2+(k-i-1)q$ base
points. A marker lies inside exactly when both its anchors do: the
only way into a marker is from its lower anchor, and the only way
out is through its upper anchor. Every other anchor pair contained
in the interval has smaller row span, as equal span forces both
endpoints.

Process types by increasing span. Once the shorter types are fixed,
the length is a known integer plus $v_{js}$ with coefficient one,
namely the markers of the pair itself, and it is independent of the
representative by the group action. Since $BR$ is a power of two
and $p$ is odd, exactly one of the $p$ numbers in $[0,pBR)$ with
the required residue is a multiple of $p$. This gives $v_{js}$.

There are $q$ pairs of each type. Hence
$|X|\le (r+1)q(L+d pBR)\le BT$. Only base points contribute
modulo $p$. Since $r+1$ is a power of two and $L=p-1$, their
number is a unit.
\end{proof}

\subsection{Reading the integer}
\head{Intervals with arbitrary endpoints}
The endpoints of an interval need not be base points, since
assignments may use the extra points; see Figure~\ref{fig:markers}.
We must decode their contributions before we can remove them.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.2cm,y=1cm,font=\small]
\node[pinpt] (x) at (0,0) {$x$};
\node[pt] (p) at (1.7,0) {$p$};
\node[pt] (a) at (3.4,0) {$a$};
\node[pt] (b) at (6.4,0) {$b$};
\node[pt] (q) at (8.1,0) {$p'$};
\node[pinpt] (y) at (9.8,0) {$y$};
\draw[hot](x)--(p);\draw[ar](p)--(a);\draw[ar](b)--(q);\draw[hot](q)--(y);
\foreach \z in {-.61,0,.61}{
 \node[dot] (m) at (4.9,\z){};
 \draw[ar,draw=teal](a)--(m);\draw[ar,draw=teal](m)--(b);}
\end{tikzpicture}
\caption{An interval with two marker endpoints. The forced base
endpoints are $p,p'$. All markers anchored at $a,b$ lie inside
whenever $p\le a<b\le p'$. Only three such markers are shown.}
\label{fig:markers}
\end{figure}
For any strict pair $x<y$ replace $x$ by its upper anchor if
it is a marker, and $y$ by its lower anchor if it is a marker.
Call the resulting base points $x',y'$. Every chain from $x$ to $y$
in the generating relations passes through them in that order.
Thus $x'\le y'$ and $[x,y]$ consists of $[x',y']$ and the removed
endpoints. If $x'<y'$, record the code of this base pair and add
the number of removed endpoints as an error. When $x'=y'$ the whole
interval has size at most three and records no code. A singleton
contributes one and an empty interval contributes zero, again with
no code.

For an assignment $a$, let $h(a)$ be the sum of its recorded codes
after gain transport. Let $\delta(a)$ sum all the errors, including
the sizes of intervals that recorded no code. A coded interval
contributes its code and at most two removed endpoints. We have
\begin{equation}\label{eq:split}
 W(a)\equiv B h(a)+\delta(a)\pmod{BR},\qquad
 0\le h(a)<R,\qquad 0\le\delta(a)\le 3M<B .
\end{equation}

\head{Reading one integer}
Write $W(a)=B l(a)+\delta(a)$ with $0\le\delta(a)<B$, so that
$l(a)\equiv h(a)\pmod R$ by \eqref{eq:split}. In base $2^B$, the
digit in position $l$ of \eqref{eq:scalar} is exactly
\[
                     \sum_{a:l(a)=l}2^{\delta(a)}.
\]
Indeed the sum at each position is at most
$|X|^N 2^{3M}\le(BT)^N 2^{3M}<2^B$, by \eqref{eq:width}
and Lemma~\ref{le:markers}. No carry can occur.
Sum the digits whose indices are congruent to $h$ modulo $R$.
The result, still an ordinary integer, is
\begin{equation}\label{eq:fold}
                  U_h=\sum_{a:h(a)=h}2^{\delta(a)} .
\end{equation}
This step uses the full scalar. The exponent support alone would
not give these sums.

\head{Removing marker images}
Reduce \eqref{eq:fold} modulo $p$. Cycle the markers inserted at one
anchor pair in disjoint $p$-cycles, which is possible because
$p\mid v_{js}$, using the same cycles throughout an orbit of anchor
pairs. This permutation commutes with gains and fixes every base
point. It preserves $h(a)$ and $\delta(a)$. Every assignment using a
marker belongs to an orbit of size $p$, so its orbit contributes
zero. This is the fixed-point argument of Faben and Jerrum
\cite[Theorem 3.4]{FJ} applied to weighted sums. Intervals between
surviving points are still measured in the enlarged poset.

\head{Why the order of the steps matters}
First extract the exact digits. Next determine the maximum number
of recorded arcs from positive integer entries. Only then reduce
the entries modulo $p$. A marker permutation preserves an entire
assignment weight. Reducing the original integer directly modulo
$p$ would mix the different exponents.

\subsection{Recovering the products}
\begin{proof}[Proof of Theorem~\ref{th:scalar}]
For an assignment, $h(a)$ is a sum of recorded codes. Each code is
one modulo $R_0$, so $h(a)\bmod R_0$ is the number of its recorded
pairs, at most the number of arcs. Among $h$ with $U_h>0$, maximize
$h\bmod R_0$. This maximum is $e=|E(D)|$. Mapping all
vertices to distinct base rows in topological order in a single
block attains the bound. When $e=0$ the value $|X|^{|V(D)|}$
determines the graph.

For $e>0$ form the polynomial
\[
             J_D(t)=\sum_{z=0}^{R_1-1}
                     (U_{e+R_0z}\bmod p)\,t^z.
\]
Each surviving assignment in this sum has $e$ recorded pairs
and uses only base points. Thus every arc contributes a strict base
pair, so $\delta=0$. Each nontrivial component lies
in a single block since different blocks are incomparable.
Writing an image as $(\rho(v),h_v)$ gives exactly the arc type
in \eqref{eq:P}. For a component $C$, the extra block contributes
$a_C$ and trial $j$ contributes $P_C((t^{u_{js}})_s)$.
Each isolate has $c=(r+1)Lq$ surviving choices. Thus for $i(D)$
isolates,
\[
      J_D(t)= c^{i(D)}\prod_C \big(a_C Q_C(t)\big),\qquad
      J_D(0)=c^{i(D)}\prod_C a_C\ne0 .
\]
Consequently $J_D(t)/J_D(0)=Q_D(t)$. Lemma~\ref{le:trial}
separates all inequivalent nonisolated parts simultaneously.
For equivalent nonisolated parts the original positive scalar
is multiplied by $|X|$ for each isolate. Since $|X|>1$, distinct
isolate counts cannot collide.

All steps to build the poset take polynomial time in $N,q,\lambda$,
including listing its order if desired. For fixed $q,\lambda$,
we have $p,L=O(N)$ and $r,S,d=O(N^2)$. Thus $R_0=O(N^2)$,
$R_1=O(N^6)$, $T=O(N^{13})$, $B=O(N^2)$ and $|X|=O(N^{15})$.
\end{proof}

\head{A lower bound for the interval test}
Even with trivial gains, a single target of size $x$ that separates
all inputs on $N$ vertices by $I_{D,X}(2)$ must satisfy
$x\ge\log_2 N-O(\log\log N)$. Choose
$m=\lceil N\log_2 N\rceil$ forward arcs for large $N$. There
are at least $\binom{M}{m}/N!$ isomorphism classes. Since every
value is a positive integer at most $x^N2^{mx}$, the bound
$\binom{M}{m}\ge(M/m)^m$ gives
\[
 x\ \ge\ \log_2(M/m)-\frac{\log_2(N!)+N\log_2 x}{m}.
\]
If $x<\log_2 N$ the fraction is bounded, and otherwise the claimed
bound already holds.

\subsection{A two-row example}
Take $N=2$, trivial gains, $p=3$, $L=2$ and just one illustrative
trial with $w_{0s}=0$. The probability guarantee uses the larger
$r$ of Section~\ref{sec:trials}. Here $M=1$, $S=2$, $R_0=2$, $R_1=4$, $R=8$,
$T=52$ and $B=32$.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Block & Weight & Code & Markers & Interval size & Size modulo $256$\\
\midrule
Extra & 0 & 1 & 30 & 32 & 32\\
Trial zero & 2 & 5 & 414 & 416 & 160\\
\bottomrule
\end{tabular}
\end{center}
The two blocks together have $448$ points. For one arc there
are $448$ equal ordered pairs, $888$ strict pairs involving
a marker and two strict base pairs. The remaining $199\,366$
ordered pairs have empty interval. Consequently
\[
 I_{D,X}(2)=199\,366+448\cdot2+888\cdot2^2+2^{32}+2^{416}.
\]
In base $2^{32}$ the nonzero positions are $0,1,13$. Folding
their indices modulo eight gives $0,1,5$. The latter two have
remainder one modulo two. Their quotients are zero and two.
Thus $J_D(t)=1+t^2$ in $\FF_3[t]$, as predicted. In a larger
graph, marker endpoints can also enter the full arc count, which
is why the orbit cancellation in Section~\ref{sec:repair} is needed.
\sect{Which targets can detect reversal?}\label{sec:dual}
We now fix a spin poset $Q$ and ask when it assigns the same value to
\emph{every} input and its reversal. Let $D\op$ reverse
each arc and invert its gain. Say $Q$ is \emph{equivariantly
self-dual} if there is a bijection $\tau:Q\to Q$ such that
\[
  x\le y\ \Longleftrightarrow\ \tau(y)\le\tau(x),\qquad
  \tau(xg)=\tau(x)g\quad(g\in\G).
\]
The bijection need not be an involution. In this section a bipartite
input has all arcs from its first part to its second.

\par\noindent\begin{minipage}{\linewidth}
\begin{main}[Reversal]\label{th:dual}
Fix a spin poset $Q$ with $s$ elements and a real $u\ge0$, $u\ne1$.
Each of the following is equivalent to equivariant self-duality.
\begin{enumerate}
\item The polynomials~\eqref{eq:refine} agree on $D$ and $D\op$
for every input and both comparisons.
\item $I_{D,Q}(u)=I_{D\op,Q}(u)$ for every connected bipartite input.
\end{enumerate}
If $d$ elements generate $\G$, the scalar test needs only these
gains and the identity, on at most $2s(1+m)$ vertices, where
$m=|\{(x,y):x\le y\}|+sd$.
\end{main}
\end{minipage}\par

At $u=1$ the value is always $s^n$. The argument for $u\ne1$
is a two-part version of the method of identifying a
target by homomorphism counts~\cite{Lov,CG}. The two parts can
initially undergo independent permutations. The order will force
the permutations to coincide.

\begin{proof}
Given $\tau$, map an assignment for $D$ to one for $D\op$ by
reversing the levels and positions, keeping each copy index and
replacing each spin by its image under $\tau$. An arc of gain $g$
traversed backwards has gain $g^{-1}$, and the inequality
$xg\le y$ becomes $\tau(y)g^{-1}\le\tau(x)$, which is equivalent to
it. The map $b\mapsto\tau(b)g^{-1}$ bijects the corresponding base
intervals. The same argument applies to strict tests and to
positions on equal base spins. This proves the first assertion and
hence the scalar equality.

Conversely, assume equality at the given $u$ on the bounded inputs.
Fix a generating set $S$ of size $d$. For $g\in S\cup\{1\}$ put
\[
 A_g(x,y)=u^{|[xg,y]_Q|},\qquad B_g(x,y)=A_{g^{-1}}(y,x).
\]
On a bipartite input the scalar is a sum over independent spin
choices at all vertices of a product of matrix entries, one per arc.
The two orientations use the families $A$ and $B$,
respectively, in the same left-to-right coordinates. By
multiplication over components the sums also agree on disconnected
tests within the vertex bound.

\head{Removing parallel arcs}
We first extend the equality to tests with at most $2s$ vertices and at most
$m$ arcs, possibly parallel. For an $s$ by $s$ real matrix
$M$ use the matrices $M(M^{\mathsf T} M)^j$ for $1\le j\le s$.
For $M=A_g$ each is realized by a path of length $2j+1$, every arc
oriented left to right with gain $g$: the scalar on the path is the
sum of the entries of the matrix, since consecutive traversals
alternate between the matrix and its transpose. The same paths give
the corresponding matrices for $M=B_g$.

The two matrices have the same singular values, since each $A_g$
is a row permutation of $A_1$ and $B_g$ is a transpose of such a
permutation. Choose a real polynomial $p$ of degree at most $s$
equal to zero at zero and one on all distinct positive squared
singular values. Then $M p(M^{\mathsf T}M)=M$ by singular value
decomposition. Thus a single arc is a linear combination of these
paths with the same coefficients on both sides. Use disjoint new
internal vertices for each path. Each path adds at most $2s$
vertices, so the resulting graphs are simple and use at most
$2s(1+m)$ vertices. Multilinearity gives equality
for the stated multigraph tests.

\head{Reading the tables}
Take one left and one right vertex for each element of $Q$.
Join the left copy of $x$ to the right copy of $y$ with gain $1$
whenever $x\le y$, and join the left copy of $x$ to the right copy
of $xg$ with gain $g$ for each $g\in S$. This multigraph test has
$2s$ vertices and at most $m$ arcs.
First require the assignment to be injective within each part.
Inclusion--exclusion on equalities within a part expresses this
sum by identifying vertices on that side. The quotients are still
among the multigraph tests. Thus sums over pairs of permutations
$\sigma,\pi$, one for each part, agree on both sides.

For $M=A,B$, sum over pairs of permutations $\sigma,\pi$ the product
\[
 \prod_{x\le y}\big(M_1(\sigma x,\pi y)-1\big)
 \prod_{g\in S}\prod_{x\in Q}\big(M_g(\sigma x,\pi(xg))-1\big).
\]
Expanding the factors $M-1$ selects at most $m$ arcs, and each
selection is an injective sum of the kind just treated. The two sums
agree. For $A$ the
identity pair contributes a nonzero term. All nonzero terms have the
same sign since $u^i-1$ has fixed strict sign for $i\ge1$.
Thus some pair for $B$ has every factor nonzero.

\head{The order fixes the matching}
Consider this pair for $B$. The first product forces $\pi(y)\le\sigma(x)$
whenever $x\le y$. Taking $x=y$ gives $\pi=\sigma$, because the
permutation $\sigma\pi^{-1}$ moves each point weakly up and such a
permutation is the identity on every cycle. Call this permutation
$\tau$. The implication
is an equivalence by counting comparable pairs, so $\tau$ reverses
the order. For $g\in S$ the
second product gives $\tau(xg)g^{-1}\le\tau(x)$ for every $x$.
Both sides permute $Q$, so the same observation gives equality.
Thus $\tau$
commutes with every generator and hence with the action.
\end{proof}

\head{Why the action matters}
Take two minimal elements below both of two maximal elements,
and let an involution $g$ exchange only the minima. The poset is
self-dual after forgetting the action. An equivariant duality
carries fixed points to fixed points. It would therefore preserve
the two-point orbit of minima, whereas an order reversal must send
minima to maxima. Orient $K_{2,3}$
from the part of size two and put the involution on just one arc.
The two orientations give $(I(0),I(2))=(78,222590)$ and
$(70,222710)$. To check this, label the spins at the two vertices of
the smaller part $x,x'$ and sum
first over the three vertices on the larger side. With $g$ the
involution and $1$ the
identity, the forward sum is
\[
 \sum_{x,x'\in Q}\left(\sum_y A_g(x,y)A_1(x',y)\right)
                   \left(\sum_y A_1(x,y)A_1(x',y)\right)^2 .
\]
Use $B$ in place of $A$ for the reverse sum.

Antichains and chains are equivariantly self-dual. For a chain
the action is trivial. Thus a target that detects reversal must
contain a strict pair. A strict pair by itself does not suffice, as
the example shows.
\sect{Avoidance and the common shift}\label{sec:positive}
Here and in Sections~\ref{sec:negative}--\ref{sec:rays} we take $D$ connected. Fix $s=|Q|$ and put
\[
 A_{D,Q}(\ell,k)=\Sle(\ell,k,1;0)=\Wh^\le_{D,Q}(\ell,k,1;1,0).
\]
Thus $A_{D,Q}(1,1)=I_{D,Q}(0)$. We use the total number of colors
$z=sk$ and study two normalized polynomials
\begin{equation}\label{eq:CF}
 C_{D,Q}(z)=\frac{(-1)^{n-1}}{z} A_{D,Q}(1,z/s),\qquad
 F_{D,Q}(z)=\frac{(-1)^n}{z} A_{D,Q}(-1,z/s).
\end{equation}
The value $-1$ refers to the outer levels after polynomial
continuation. Thus $C$ is the one-level polynomial and $F$ the
evaluation at minus one level; we also speak of the $C$ and $F$
models. By~\eqref{eq:expand} both numerators have a factor
$z$, since every selected set contributes a positive power of $k$.
By Lemma~\ref{lem:cut} the second sum selects the dijoins.
We abbreviate these polynomials to $C,F$.

\begin{cor}[Reconstruction from the normalized values]\label{cor:bridge}
On connected reduced inputs the values $F_{D,Q}(|Q|)$, with $Q$
ranging over the free targets of Theorem~\ref{thm:table}, determine
$D$ up to switching and directed isomorphism. Allowing one balanced
shortcut already permits failure, even with access to every $F_{D,Q}(z)$.
\end{cor}
\begin{proof}
Multiplying each value by $|Q|$ gives the target counts at
$\ell=-1$, $k=m=1$, $t=0$, up to the common sign $(-1)^n$.
Apply the inverse of Theorem~\ref{thm:table}. By Lemma~\ref{lem:cut}
the nonzero entries correspond to reduced spanning dijoins without
implied arcs. The full set $E$ is such a dijoin and has the
unique largest arc count. The unknown common sign affects no support.
The identity-gain pair in Theorem~\ref{thm:bad} gives the failure.
\end{proof}

A real number $a$ is an admissible shift for $P$ if $P(a-X)$ has
nonnegative coefficients. If $a>0$ is admissible and $P$ is not
constant, then $P(z)>0$ for $0<z<a$. A shift is \emph{uniform} for
$Q$ and one of
the two models if it is admissible for every connected input of
every size and all gains. Write $\Stab(x)=\{g\in\G:xg=x\}$.

\par\noindent\begin{minipage}{\linewidth}
\begin{main}[Stabilizers and positivity]\label{th:ordered}
For each of $C$ and $F$ the largest uniform shift is one precisely
when $Q$ is an antichain and the following two conditions hold.

\begin{enumerate}
\item The distinct point stabilizers form a chain
      $H_1\subsetneq\cdots\subsetneq H_r$.
\item With $m_i=|\{x\in Q:\Stab(x)=H_i\}|$, we have
\[
                     m_i\ \ge\ m_1+\cdots+m_{i-1}
                     \quad(2\le i\le r).
\]
\end{enumerate}

In this case every normalized polynomial is positive on $[0,1)$.
Otherwise the largest uniform shift is zero and positive real roots
approach zero. These statements remain true when restricted to
bipartite inputs in which no arc admits another directed path with
the same ends.
\end{main}
\end{minipage}\par

With identity gains every antichain acts like one spin after
normalization, since the normalized polynomials then do not depend
on the action. A single transposition on three spins can destroy
the common interval $(0,1)$, as Section~\ref{sec:example} shows.

\subsection{Forests and directed cuts}\label{sec:forests}

Write $d=n-1$ and let $c(J)$ count components on the full vertex
set. The two models differ in the family $\DD$ of selected sets:
for $C$ use $\DD=2^E$, and for $F$ take $\DD$ to consist of
the \emph{dijoins}, the sets meeting every cut with all crossing
arcs directed the same way. Write $P$ for the polynomial in use and
$N(J)$ for the number of spin assignments satisfying all weak
comparisons on $J$. Then
\begin{equation}\label{eq:sub}
 P(z)=\sum_{J\in\DD}(-1)^{d+|J|}
                  z^{c(J)-1}\frac{N(J)}{s^{c(J)}} .
\end{equation}

Indeed $N(J)=H_1(P_J,Q)$. Apply~\eqref{eq:expand} at avoidance and
use Lemma~\ref{lem:cut} for $F$. Both signs reduce to the one
in~\eqref{eq:sub}.

\head{The sign at zero}
We use broken-circuit cancellation, as in~\cite{DT}.
Fix a total edge order. For a fixed spin assignment retain the
arcs $vw$ satisfying $a_v g_{vw}\le a_w$ and call them successful.
Only selected sets made of successful arcs contribute. Among the
unselected edges, toggle the greatest successful edge whose ends
are connected by strictly greater selected edges. Toggling it
changes neither its own eligibility nor that of any larger edge.
The toggle preserves components and membership in $\DD$, so the two
sets cancel with equal weight. The survivors are forests containing no
cycle of successful edges with its least edge removed. A surviving forest has $n-c(J)$ edges, so its sign in
\eqref{eq:sub} is $(-1)^{c(J)-1}$. Thus $P(-X)$ has nonnegative coefficients. More explicitly, writing
$h_Q(J)$ for the number of assignments on which all forest edges
succeed and all edges closing a path of larger forest edges fail,
we obtain
\begin{equation}\label{eq:counts}
 [X^i]P(-X)=s^{-(i+1)}
   \sum_{\substack{J\in\DD\ {\rm forest}\\c(J)=i+1}} h_Q(J).
\end{equation}
The lexicographically first
spanning tree survives on all $s$ assignments transporting its root
spin by equality,
so $P(0)\ge1$. This includes the one-vertex case.

\head{Degree and the interior polynomial}
Write $\nu(D)$ for the minimum size of a dijoin and $\mathcal J$
for the family of minimum dijoins. The following comparison also
describes the highest nonzero degree for arbitrary gains.

\begin{prop}\label{prop:leading}
For $b=n-1-\nu(D)$ and every real $a$, $F(a-X)$ has degree $b$ and
\begin{equation}\label{eq:top}
 [X^b] F(a-X)=s^{-(b+1)}\sum_{J\in\mathcal J}N(J).
\end{equation}
This coefficient is $|\mathcal J|$ for antichains.
\end{prop}
\begin{proof}
A minimum dijoin is a forest because removing a cycle edge
does not change its components or the cuts it meets.

Each component of a minimum dijoin is an induced tree. To prove
this, suppose an unused edge joins two vertices of a component.
The tree path and this edge make an undirected cycle $C$ of length
$h\ge3$. Traverse $C$ and split its arcs into those agreeing with
the traversal and those opposed to it. Every directed cut crossing
$C$ meets both classes, since the traversal must both enter and
leave the cut shore. Replace the $h-1$ tree edges on $C$ by the
smaller class. The result still meets every directed cut and uses
at most $\lfloor h/2\rfloor<h-1$ arcs on $C$, a contradiction.

Consequently no minimum dijoin contains a broken path, even
before fixing the spins. All its satisfying assignments survive the
cancellation. No larger forest contributes in degree $b$. Each
minimum dijoin has
$b+1$ components, so equality transport alone supplies $s^{b+1}$
assignments, all of them in the antichain case. Reading the
degree-$b$ term of~\eqref{eq:sub} proves the assertion.
Translation preserves that coefficient.
\end{proof}

K\'alm\'an and T\'othm\'er\'esz \cite[Theorems 1.1 and 1.3]{KT}
give the same degree for the interior polynomial of the extended
root polytope. Their leading coefficient counts the distinct vectors
\[
                  \sum_{uv\in J}(\mathbf e_v-\mathbf e_u),
                   \qquad J\in\mathcal J.
\]
It is therefore at most the antichain coefficient in
\eqref{eq:top}, which is the number of minimum dijoins, with
equality exactly when these vectors distinguish
minimum dijoins. For $K_{2,2}$ oriented from one part to the other,
the two perfect matchings are exactly the minimum dijoins. Each
meets every cut, since contraction leaves two mutually reachable
vertices. The four cuts isolating single vertices force a two-edge
dijoin to be a perfect matching. The two matchings have the same
vector. Thus the leading coefficients are two and one, respectively.
\subsection{Partitioning the forests}\label{sec:links}
We prove sufficiency in Theorem~\ref{th:ordered} first. Assume $Q$
is an antichain until Section~\ref{sec:strict}.

Write $P_0$ for the polynomial on the same input
with one spin and trivial gains. Under both stabilizer conditions we
will show that
\begin{equation}\label{eq:strong}
              P_0(1-X)\ \preceq\ P(1-X),
\end{equation}
where $\preceq$ means coefficientwise comparison. Once this is
known, the shift by one is admissible for every input, because
$P_0(1-X)$ has nonnegative coefficients by the case
$B=L=\emptyset$ in \eqref{eq:proof} below.

For a forest $J$, let $\ac(J)$ consist of edges $e$ whose ends
are joined in $J$ by a path of edges greater than $e$. Call these
edges active. Let $B(J)$ be the union of those paths, using the
empty forest if there are none. Each path is unique. By the
toggle argument, only forests survive and
\begin{equation}\label{eq:forest}
        P(z)=\sum_{J\in\DD,\ J\ {\rm forest}}
                         (-z)^{d-|J|}w(J).
\end{equation}
Here $w(J)$ is the probability that every active edge fails,
after choosing a uniform spin independently at one root of each
tree of $J$ and transporting along the tree. Before testing the
active edges there are exactly $s^{c(J)}$ such assignments, so
$w(J)=h_Q(J)/s^{c(J)}$.

\head{What the paths determine}
For each possible $B=B(J)$ write
\[
 K_B=\{T:T\text{ is a forest and }\ac(T)\subseteq\ac(B)\}.
\]
Then $\ac(B)=\ac(J)$ and $B(B)=B$. Moreover,
\[
                 B(T)=B\quad\Longleftrightarrow\quad
                      B\subseteq T\in K_B .
\]
Indeed the inclusion keeps all the old paths. Membership in $K_B$
prevents new active edges, and a forest cannot change an old path.
The family $K_B$ is a simplicial complex on the edge set. It
forbids dependence and exactly the broken paths from cycles
whose least edge lies outside $\ac(B)$.

For a triangle ordered $1<2<3$, the forest $\{2,3\}$ has just
one active edge, namely 1, and both its edges belong to $B$.
For any other forest of the triangle $B$ is empty. A larger graph
may have several disjoint paths in $B$, joined by edges of $T$
on which no active test depends directly.

\begin{lem}\label{lem:link}
For $B\subseteq U\in K_B$, the polynomial
\[
     L_{B,U}(X)=\sum_{\substack{U\subseteq T\in K_B\\T\in\DD}}
                                  (X-1)^{d-|T|}
\]
has nonnegative coefficients for either choice of $\DD$.
\end{lem}
\begin{proof}

For $d=0$ the only $T$ is empty and the sum is one. Suppose $d\ge1$.

\head{All forests}
For a spanning tree $R$ let $I(R)$ be the set of its edges least
on their fundamental cuts, the internally active edges. The
activity partition of
Tutte and Crapo~\cite{Crapo,LV}, restricted to forests, gives
the intervals $[R\setminus I(R),R]$. Indeed, a forest $T\subseteq R$
has $R$ as its lexicographically first containing tree exactly when
every edge of $R\setminus T$ is internally active. Otherwise replace
a missing passive edge by a smaller edge on its cut. Conversely, the
first new edge of any earlier tree containing $T$ would cross the
fundamental cut of a larger edge of $R\setminus T$.

An edge outside $R$ is externally active when a path of $R$ joins
its ends using only edges greater than it. No such path uses an
edge of $I(R)$,
since the smaller closing edge crosses its cut. Thus $B(T)=B(R)$
throughout this interval. When $\DD=2^E$, the sets $T$ counted by
$L_{B,U}$ are the forests between $R\setminus I(R)\cup B\cup U$ and
$R$, over the trees $R\supseteq U$ with $B(R)=B$. Summing over
optional edges gives the explicit formula
\[
 L_{B,U}(X)=\sum_{\substack{R\supseteq U\\B(R)=B}}X^{|I(R)\setminus U|}.
\]
This proves the assertion for $C$.

\head{Why the dijoin restriction matters}
Orient $K_4$ by $0<1<2<3$ and put the edges $01,13,02$ first in
that order. They form the earliest tree $R$, with every edge
internally active. The directed cuts meet it in $\{01,02\}$,
$\{13,02\}$ and $\{13\}$. In its interval only $R,\{01,13\}$
and $\{13,02\}$ are dijoins. They contribute $2X-1$ when
$B=U=\emptyset$. Thus positivity for individual intervals fails.

\head{The relative complex}
We give the argument for $F$, so that $T\in\DD$ means that $T$ meets
every directed cut. Regard $K_B$ as a simplicial complex and call a
spanning tree a basis.
Every face extends to its lexicographically first containing basis.
If this basis contained a forbidden broken path, a path member
outside the face could be replaced by the smaller omitted edge.
Call a basis \emph{valid} when it contains no forbidden broken
path, so that it lies in $K_B$. The valid bases are the
facets of $K_B$, and in lexicographic order they
shell $K_B$. Indeed, for
an earlier basis $A$ and a later basis $T$, add the first edge
of $A\triangle T$ to $T$. Its circuit contains an edge $f$ of
$T\setminus A$. The first basis extending $T-f$ is valid and earlier
than $T$. It meets $T$ in a ridge containing $A\cap T$.
The same proof works on a flat since a circuit with all but one
member in the flat lies in it.

Take as boundary the faces of $K_B$ missing a directed cut.
A face lies on the boundary exactly when its arc vectors
$b_{uv}=\mathbf e_v-\mathbf e_u$ lie on a proper face of their
cone. For a missed cut, the indicator of the head shore gives a
supporting functional. Conversely a supporting functional is a
nonconstant weakly increasing potential, constant along the
selected edges, and an intermediate threshold gives a missed cut.

The arc vectors span a space of dimension $d$ by connectedness.
A topological numbering is strictly positive on the arc vectors.
Intersect the cone with the affine hyperplane where this functional
equals one. The resulting polytope has dimension $d-1$. Each face
$G$ selects the set of edges whose rays meet $G$, a flat of rank
$\dim G+1$. Indeed the corresponding cone face is cut out by a
supporting functional, so its span contains no other generators.
The complexes obtained by restricting $K_B$ to two faces intersect
in the restriction to their common face. Use a line shelling of the
boundary of the section~\cite{BM}.

For the gluing step, let $X_Q$ denote the restriction over a face $Q$,
including $X_\varnothing=\{\emptyset\}$. It suffices to consider a pure
shellable polytopal subcomplex of dimension $m$ with facets
$Q_1,\ldots,Q_s$. The restrictions on faces satisfy
$X_Q\cap X_{Q'}=X_{Q\cap Q'}$, and $X_Q$ is Cohen--Macaulay of dimension
$\dim Q$. We prove by induction on $m$ that the union of the restrictions
over the facets is Cohen--Macaulay of dimension $m$.

In dimension $-1$ the union is $\{\emptyset\}$. At a subsequent shelling
step $j>1$, the intersection of $Q_j$ with the preceding facets is the
union of an initial segment of a shelling of $\partial Q_j$. It is pure
of dimension $m-1$ and shellable. By the intersection identity, the
intersection of $X_{Q_j}$ with the preceding union is exactly the
union of the restrictions over this attaching subcomplex. By the
dimension induction it is Cohen--Macaulay of dimension $m-1$. This
includes $m=0$, where the attaching subcomplex has only the empty face.

The first piece and every subsequent union are pure of dimension $m$,
since each added piece is pure of that dimension. For a face $F$ in both
parts, the two links have dimension $m-|F|$ and their intersection is the
link in the attaching complex, of dimension $m-1-|F|$. The reduced
Mayer--Vietoris sequence gives vanishing below $m-|F|$ for the union link:
in degree $i<m-|F|$ the homology of the two links in degree $i$ and that
of the intersection in degree $i-1$ both vanish. For a face belonging
to just one part the link is unchanged. This proves the assertion,
including the link of the empty face.

Thus $K_B$ is Cohen--Macaulay of dimension $d-1$ and its boundary is
Cohen--Macaulay of dimension $d-2$. Put $h=d-|U|$. If $U$ lies on the
boundary, its links in these two complexes are Cohen--Macaulay of
dimensions $h-1$ and $h-2$. The second is a subcomplex of the first,
so Corollary~1.10 of~\cite{AS} gives the relative Cohen--Macaulay
property. If $U$ is outside the boundary, the second link is void
and the relative module is the ordinary ring of the first link.
If $h=0$, $U$ is a spanning tree and the sum is $1$; so assume
$h\ge1$ in the Hilbert-series argument.
Its faces are exactly $T\setminus U$ with $T$ in the sum defining
$L_{B,U}$. With $h=d-|U|$, the numerator of the face module's
Hilbert series over $(1-y)^h$ is
\[
 \sum_T y^{|T|-|U|}(1-y)^{d-|T|}=y^h L_{B,U}(1/y).
\]
This numerator has nonnegative coefficients, since over an
infinite field it is the Hilbert series after reduction by a
linear system of parameters~\cite{StanleyCC}: the parameters act as
a regular sequence of length $h$, and the numerator records graded
dimensions of the quotient. Reversing the coefficients recovers
$L_{B,U}(X)$ with nonnegative coefficients.
\end{proof}

\subsection{The expansion by stabilizer levels}
Suppose the stabilizers form a chain. They are normal since
conjugation permutes them and preserves inclusion. Transport
therefore preserves the stabilizer, so the index $i$ with
$\Stab(x)=H_i$ is meaningful for a transported spin. Let
$p_i=m_i/s$ be the probability that a uniform spin has index $i$,
and choose a random index with law $(p_1,\dots,p_r)$.

Contract the components of $B$, including isolated vertices, and
call the contracted vertices $v$. Each tree of $B$ is rooted, and
its root spin is transported along the tree. Every active edge has
both ends in one such tree, since its witnessing path lies in $B$.
Its test asks whether the root spin is moved by a group element,
obtained by traveling from the root to one end of the edge, along
that edge and back through the tree. Because the stabilizers form
a chain, the root indices for which one element moves the root
spin form an initial segment, possibly empty or full. Intersecting
these segments over the active edges at $v$, write $a_v$ for
the indicator of the resulting initial segment.

Give the contracted vertices independent indices $i_v$ with law
$p$. Write $\delta(i,j)=\one_{\{i=j\}}/p_i$. For every $B\subseteq T\in K_B$,
\begin{equation}\label{eq:kernel}
 w(T)=\E\left[\prod_v a_v(i_v)
                     \prod_{uv\in T\setminus B}\delta(i_u,i_v)\right].
\end{equation}
Indeed $T/B$ is a forest, and the factors $\delta$ force equal
indices along its edges. In a tree of $T/B$ with $b$ vertices assigned the
same index $i$, the probability $p_i^b$ is divided by $p_i^{b-1}$.
This gives the single root law required in \eqref{eq:forest}.
Only the indices matter for the active tests.

\head{Orthogonal functions for the chain}
Write $q_j=p_1+\cdots+p_j$. For $2\le j\le r$ define
\[
 u_j(i)=
 \begin{cases}
  1 & i<j,\\
  -q_{j-1}/p_j & i=j,\\
  0 & i>j.
 \end{cases}
\]
These functions have mean zero. If $i<j$, then $u_i u_j=u_i$,
so the functions are orthogonal. Divide each by its positive norm
to obtain $\psi_j$. Together with the constant one they form an
orthonormal basis. In particular
\[
        \delta(i,l)=1+\sum_{j=2}^r\psi_j(i)\psi_j(l).
\]

Suppose $q_{j-1}\le p_j$ for every $j\ge2$, which is condition~2
in Theorem~\ref{th:ordered}. For every initial
segment indicator $a$ and every list of indices $j_1,\dots,j_b$,
\begin{equation}\label{eq:mixed}
         \E[a\,\psi_{j_1}\cdots\psi_{j_b}]\ge0 .
\end{equation}
For an empty list this is immediate. Otherwise take the smallest
index $j$ in the list and let $h$ be its multiplicity. On its
support all larger unnormalized functions are one. Up to positive
scaling the expression is $\E[a u_j^h]$. A segment ending before
$j$ gives a nonnegative value. A segment reaching $j$ gives
\[
          q_{j-1}+(-1)^h p_j(q_{j-1}/p_j)^h\ \ge\ 0 .
\]
This is an elementary instance of nonnegative multiplication
coefficients in an orthogonal basis \cite[Section 2]{BH}.

The specific functions here are classical. In Voit's construction
of hypergroups on the nonnegative integers
\cite[Definition 5.1 and Lemma 5.2]{Voit}, put
$c_{j-1}=m_j/m_1$ and $b_{j-1}=q_{j-1}/p_j$ for $j\ge2$, with $c_0=1$.
Then $u_j(i)$ is his character $\alpha_{j-1}(i-1)$ restricted to
the finite chain. The coefficient of the mass at $j-1$ in its
convolution square is $1-b_{j-1}$. Its nonnegativity is exactly
our mass condition. See also Kumar, Ross and Singh~\cite{KRS}
and their addendum~\cite{Add}. We need the prefix restriction
in~\eqref{eq:mixed} because different active paths can impose
different conditions on the spins.

\head{Summing the nonconstant terms}
For $L\subseteq T\setminus B$ use the nonconstant part of $\delta$
exactly on $L$. Denote the resulting expectation by $b_{B,L}$.
It depends on $B,L$ alone. Equivalently, label each edge of $L$
by an index $j\ge2$, take the product over vertices of
\eqref{eq:mixed} using the incident labels, and sum over all labelings.
Thus $b_{B,L}\ge0$. Expanding every factor $\delta$
in \eqref{eq:kernel} and using \eqref{eq:forest} and \eqref{eq:kernel}
now give
\begin{equation}\label{eq:proof}
 P(1-X)=\sum_B\ \sum_{\substack{L\cap B=\emptyset\\B\cup L\in K_B}}
                      b_{B,L}\,L_{B,B\cup L}(X).
\end{equation}
The summand for $B=L=\emptyset$ is $P_0(1-X)$, since $K_\emptyset$
is the ordinary broken-circuit complex. Lemma~\ref{lem:link}
proves \eqref{eq:strong} and the shift-one assertion.

\head{Equality in the lower bound}
Equality holds exactly when every cycle gain acts trivially.
That condition makes the two forest formulas identical. Otherwise
put one edge of an offending cycle first, then a spanning tree
containing the rest of the cycle, then all remaining edges. Only
the first edge is active for this tree. Its failure probability is
positive. At $X=1$ only trees contribute, and all ordinary
no-broken-circuit trees already contribute one. This proves strictness.
\sect{Constructing negative values}\label{sec:negative}
Continue to assume that the spins are incomparable. We use only
trees of blocks, each block an edge or a square. A square consists
of two paths of length two from a common source to a common sink.
Each block meets the graph already built at a single vertex.
The resulting graphs are simple, bipartite and acyclically oriented.
There is no alternative directed path for any arc since each
undirected cycle is confined to a square.

\head{Conditioning at a vertex}
For a selected subset in \eqref{eq:sub}, each component can be
assigned a uniform root spin, transported along a tree and tested
on the remaining edges. Suppose now that the graph is glued from
two parts at one articulation vertex, and condition on the spin
there. A selected set splits into a selected set of each part.
The conditional expressions of the parts multiply.
Indeed $d$ and $c(J)-1$ add under gluing. For $F$, a directed cut of
one part extends to the whole graph by putting the other part on the
shore of the shared vertex. Conversely every cut in question
restricts to a nonempty one in at least one part. Thus the dijoin
condition also separates. Average over the shared spin at the end.

\head{Two elementary operators}
Write $\Pi f=\E f$ for the constant mean on uniform spins and
$R=I-\Pi$. Attach a function $f$ at the far terminal. For $C$ an
identity edge gives $f-z\Pi f$. For $F$ use an identity square with
the two internal vertices as terminals. The four spanning trees
and the full cycle give $(4-1)f$, since they force all spins equal.
The two full paths taken separately
give $-2z\Pi f$, since each leaves the far terminal free. These are
all the dijoins. Thus the two operators are
\[
          T_C=R+(1-z)\Pi,\qquad T_F=3R+(3-2z)\Pi .
\]
For fixed $0<z<1$, a chain of $l$ blocks gives $T_C^l$ or
$3^{-l}T_F^l$ after positive scaling. Both tend to $R$ as
$l\to\infty$ since the two projections are complementary.

\head{Selecting moved spins}
Attach a square at its source, with gain $g$ on a final arc and
identity elsewhere. Conditional on the source spin $x$ it contributes
$\alpha(z)-\one_{\{xg=x\}}$, with
\[
        \alpha_C(z)=4-6z+4z^2-z^3,\qquad
        \alpha_F(z)=4-2z .
\]
In the first case count all proper subsets of four edges by size.
In the second count just the four trees and two paths. The full
cycle contributes the negative fixed-point indicator in both cases.
Both $\alpha$ exceed one for $0<z<1$, since
$\alpha_C(z)-1=(1-z)(z^2-3z+3)$ and $\alpha_F(z)-1=3-2z$.

For a set $U\subseteq\Gamma$, attach $k'$ such squares for each
$g\in U$ at the same vertex. Divide by $\alpha^{k'|U|}$.
As $k'\to\infty$ this gives the indicator of
\[
        M_U=\{x:xg\ne x\text{ for every }g\in U\}.
\]
These sets are closed under intersection and include $Q$.

\subsection{Why both conditions are necessary}
The preceding operators allow us to test a conditional mean.
Take a nonempty set $W=M_U$ and let $A_1,\ldots,A_b$ be sets of
the same form contained in $W$. Write $\mu$ for the uniform law,
$p=\mu(W)$ and $q_i=\mu(A_i)/p$, the conditional probabilities.

\begin{lem}\label{lem:test}
If
\[
          \E\left[\one_W\prod_{i=1}^b(\one_{A_i}-q_i)\right]<0 ,
\]
then for each fixed $0<z<1$ there is an input with $P(z)<0$.
This holds separately for $C$ and $F$.
\end{lem}
\begin{proof}
Take a star with $b$ arms and insert $t$ internal vertices on
each arm. Mark the center and all internal vertices with $W$ and
the leaves with $A_i$, using the indicators just constructed.
Replace each edge by a chain of blocks, as in the two elementary
operators. For fixed $t$, first take the limits of the
positively normalized attachments and chains. The resulting
calculation uses the indicated marks and the operator $R$.

The message arriving at the center from arm $i$ is $f_t$, where
$f_0=R\one_{A_i}$ and $f_{j+1}=R(\one_W f_j)$. On $W$ we have
\[
             f_t=\one_{A_i}-q_i+q_i(1-p)^{t+1}.
\]
Indeed the initial conditional mean is $q_i(1-p)$. Each step
multiplies this mean by $1-p$ and preserves the centered part on
$W$. The center contributes the mean of the product times $\one_W$.
As $t$ grows the displayed expression tends to $\one_{A_i}-q_i$.
Choose a finite $t$ giving a strict negative sign in the limiting
calculation. Then choose finite chains and attachments large enough
to preserve that sign by continuity. All scalings were positive.
\end{proof}

\head{Incomparable stabilizers}
Take stabilizers $H,K$ and $g\in H\setminus K$, $h\in K\setminus H$.
Use $W=M_{\{gh\}}$, $A=W\cap M_{\{g\}}$, $B=W\cap M_{\{h\}}$.
Neither subgroup contains $gh$, so $W$ meets both stabilizer
classes. The sets $W\setminus A$ and
$W\setminus B$ are nonempty and disjoint, since a spin fixed by
both factors is fixed by their product. The two-arm expression is
\[
          -\mu(W\setminus A)\mu(W\setminus B)/\mu(W)<0 .
\]
No commutativity or minimality of the subgroups is needed.

\head{A failed multiplicity bound}
For a chain put $W_i=M_{\Gamma\setminus H_i}$. It consists of the
spins of index at most $i$. If $m_i<m_1+\cdots+m_{i-1}$, use
$W=W_i$ and three copies of $A=W_{i-1}$. Then
$q=\mu(A)/\mu(W)\in(1/2,1)$. The three-arm expression equals
$\mu(W)q(1-q)(1-2q)<0$. This detects a failure at any level.

\subsection{Two examples for the same involution}\label{sec:example}
Let $g$ swap two of three spins and fix the third. Join three leaves
to one center. At each leaf attach one square marked by $g$.
For $C$ each arm is a single edge. For $F$ each arm is a chain of
three identity squares joined through their internal vertices.
The following diagram shows both constructions.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,scale=.99]
\tikzset{pt/.style={fill=ink,circle,inner sep=1.6pt}, gr/.style={draw=teal,line width=.9pt},
  zz/.style={-{Stealth[length=1.4mm]},draw=teal,line width=.76pt}}
\foreach \off/\mode in {0/0,7.3/1}{
\begin{scope}[xshift=\off cm]
\node[pt] (o) at (0,0) {};
\foreach \ang in {90,210,330}{
\begin{scope}[rotate=\ang]
\ifnum\mode=0
\draw[zz] (0,0)--(2.07,0);
\else
\foreach \a in {0,.69,1.38}{
\begin{scope}[xshift=\a cm]
\draw[zz] (.345,-.325)--(0,0);
\draw[zz] (.345,-.325)--(.69,0);
\draw[zz] (0,0)--(.345,.325);
\draw[zz] (.69,0)--(.345,.325);
\foreach \xx/\yy in {.345/-.325,.345/.325,.69/0}
 \node[pt] at (\xx,\yy) {};
\end{scope}}
\fi
\draw[zz] (2.07,0)--(2.56,.43);
\draw[zz,draw=rust,line width=1pt] (2.56,.43)--(3.05,0);
\draw[zz] (2.07,0)--(2.56,-.43);
\draw[zz] (2.56,-.43)--(3.05,0);
\foreach \xx/\yy in {2.07/0,2.56/.43,2.56/-.43,3.05/0}
 \node[pt] at (\xx,\yy) {};
\node[font=\small,text=rust] at (2.94,.48) {$g$};
\end{scope}}
\node[font=\sffamily\small,text=ink] at (0,-2.16)
 {\ifnum\mode=0 $C$ on 13 vertices\else $F$ on 37 vertices\fi};
\end{scope}}
\end{tikzpicture}

{\small The brown arcs have gain $g$. All other gains are identity.}
\end{center}

\head{One level}
At $z=1$ the leaf weight is $(1,1,0)$. The edge operator $T_C$
subtracts the mean, so each arm gives $(1,1,-2)/3$. Averaging
the cube at the common center gives
\[
                        C(1)=\frac{2-8}{81}=-\frac2{27}.
\]

\head{Minus one level}
Here the leaf weight is $(2,2,1)$. At $z=1$ the chain operator
is $T_F^3=27R+\Pi$. Thus the arm gives $(32,32,-49)/3$ and
\[
                    F(1)=\frac{2\cdot32^3-49^3}{81}
                          =-\frac{17371}{27}.
\]
Each of these two examples has a root strictly between zero and one.
The statement about roots arbitrarily close to zero requires the
families in Lemma~\ref{lem:test}.

\head{A sharp boundary}
Add one more fixed spin to the same action. The masses of the
two stabilizers are now equal. Odd moments of the single contrast
vanish before restriction to a proper initial segment, and all
the mixed moments in \eqref{eq:mixed} are nonnegative. Every
input now satisfies the coefficient bound \eqref{eq:strong}.
\subsection{A uniform bound for all spin posets with a strict pair}\label{sec:strict}
An incoming leaf, joined by an arc directed toward the vertex,
favors a spin with a large lower set. An outgoing
leaf favors one with a large upper set. The largest two distinct
lower set sizes can differ by just one, so single arcs need not
separate two spins by a constant factor. We replace single arcs by
directed paths of length two. This gives a gap independent of the
target.

Put $L(x)=|\{y:y\le x\}|$, $U(x)=|\{y:y\ge x\}|$ and define
\[
 f(x)=\sum_{y\le x}L(y),\qquad g(x)=\sum_{y\ge x}U(y),\qquad
 f_*=\max_x f(x),\quad g_*=\max_x g(x).
\]
Thus $f(x)$ and $g(x)$ count weakly increasing triples ending
and starting at $x$, respectively. They are the weights of a path of
length two into $x$ and out of $x$. All gains in this subsection
are the identity.

\begin{lem}[Two-edge paths]\label{lem:gap}
If $Q$ contains a strict pair, then
\[
                   f(x)g(y)\le\tfrac49 f_*g_*\qquad(x\le y).
\]
The constant $4/9$ is best possible over finite posets.
\end{lem}
\begin{proof}
Since $g$ decreases weakly, it suffices to take $y=x$. If $x$ is
minimal or maximal, one of the counts is one and the other maximum
is at least three, because a strict pair forces a lower or an upper
set of size at least two. The ratio is then at most $1/3$.
Otherwise put $a=f(x)/L(x)$ and $b=g(x)/U(x)$, the average of $L$
below $x$ and the average of $U$ above $x$. The average of
$|[x,v]|$ over $v\ge x$ is $b$, by counting pairs $x\le u\le v$.
Choose $v$ attaining the largest such size. Each point of $(x,v]$
adds at least $L(x)$ to $f(v)-f(x)$. We obtain
\[
 f_*\ge L(x)(a+\max\{1,b-1\}),\qquad
 g_*\ge U(x)(b+\max\{1,a-1\})
\]
by duality.
If $a+b\ge4$, the desired ratio is at most
$ab/(a+b-1)^2\le4/9$. If $a+b\le4$, it is at most
$ab/((a+1)(b+1))\le4/9$, again by $4ab\le(a+b)^2$.
For sharpness put a single point between two antichains of $m$
points each, with all comparisons between consecutive levels.
At the middle point the ratio is $((2m+1)/(3m+3))^2$.
\end{proof}

\begin{prop}[Uniform witnesses]\label{prop:uniform}
Let $Q$ have $s$ points and a strict pair. If $r\ge1$ is an integer
and
\begin{equation}\label{eq:uniform}
                   8s^3(2/3)^r<\epsilon\le 1/16,
\end{equation}
then each of $C$ and $F$ has a root in $(0,\epsilon)$ on a connected
bipartite input with no alternate directed path for any arc.
For $C$ the input is a tree on $8r+2$ vertices. For $F$ it has
$16r+8$ vertices and one undirected cycle.
\end{prop}
\begin{proof}
\emph{One level.}
On a tree, expanding~\eqref{eq:sub} over all subsets gives
$C(z)=\E\prod_{uv}(s\one_{\{x_u\le x_v\}}-z)$ for independent
uniform spins. Give the tail of a single arc $2r$ incoming paths
of length two and its head $2r$ outgoing paths of length two.
Fix the spin $x$ at the tail, the endpoint shared by the incoming
paths. Summing over the two other spins of one such path and
dividing by $s^2$ gives its conditional
factor, with $m=s^{-1}\sum_x L(x)=s^{-1}\sum_x U(x)$:
\[
 f_z(x)=f(x)-z(L(x)+m)+z^2.
\]
The outgoing factor $g_z$ is the dual expression. For $0<z\le1/16$
we have $f(x)-2zf_*\le f_z(x)\le f(x)$ and likewise for $g_z$.
Thus $|f_z(x)g_z(y)|\le(4/9)f_*g_*$ for $x\le y$ by
Lemma~\ref{lem:gap}, since a negative factor has relative magnitude
at most $2z$. The maxima of $f_z,g_z$ are at least $1-2z$ times
the respective original maxima. Bounding the terms with
$x_u\le x_v$ from above and all others from below, the even powers
give
\[
 \frac{s^2 C(z)}{(f_*g_*)^{2r}}
 \le s^3(4/9)^{2r}-z(1-2z)^{4r}.
\]
At $z=\epsilon$ this is negative by~\eqref{eq:uniform}, since
$(4/9)/(1-2z)^2<2/3$.

\smallskip\noindent
\emph{Minus one level.}
Take the two directed paths $0\to1\to2\to3\to4$ and $0\to w\to4$.
Add a copy $0'\to w'\to2$ of the short path. As in
Figure~\ref{fig:leaves}, attach $2r$ incoming two-edge paths
at each of $0,0'$ and $2r$ outgoing ones at each of $1,3$.
All added paths have disjoint new vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.38cm,y=1cm]
\foreach \i/\x/\y/\txt in {0/0/0/0,p/2.8/1.94/{0'}}{
 \node[pt,draw=teal,fill=teal!11] (z\i) at (\x,\y) {$\txt$};}
\node[pt] (z2) at (2.8,0) {$2$};
\node[pt] (z4) at (5.6,0) {$4$};
\foreach \i/\x in {1/1.4,3/4.2}{
 \node[pinpt] (z\i) at (\x,0) {$\i$};}
\node[pt] (zw) at (2.8,-1.07) {$w$};
\node[pt] (zv) at (2.8,.97) {$w'$};
\foreach \i/\j in {0/1,1/2,2/3,3/4,0/w,w/4,p/v,v/2}{
 \draw[ar] (z\i)--(z\j);}
\foreach \yp/\col/\x/\midpt/\farpt in {.78/teal/7.56/6.92/6.31,-.42/rust/6.31/6.95/7.56}{
 \node[circle,draw=\col,fill=\col!10,minimum size=5.1mm,inner sep=.3pt] (end) at (\x,\yp) {$x$};
 \node[dot,fill=\col] (mid) at (\midpt,\yp) {};
 \node[dot,fill=\col] (far) at (\farpt,\yp) {};
 \ifdim\yp pt>0pt
   \draw[ar,draw=\col] (far)--(mid);\draw[ar,draw=\col] (mid)--(end);
 \else
   \draw[ar,draw=\col] (end)--(mid);\draw[ar,draw=\col] (mid)--(far);
 \fi}
\node[anchor=west,font=\sffamily\footnotesize,text=teal] at (7.86,.78) {$2r$ paths into $x$};
\node[anchor=west,font=\sffamily\footnotesize,text=rust] at (7.86,-.42) {$2r$ paths out of $x$};
\end{tikzpicture}
\caption{The four attachment sites for $F$. The bridges from
$0'$ to $2$ duplicate the short path from $0$ to $4$. They also
force $x_{0'}\le x_2$, so vertex $2$ needs no attachment.}\label{fig:leaves}
\end{figure}
A dijoin must contain every bridge. On the cycle it must contain
one whole path from $0$ to $4$. Indeed each directed cut of the
cycle meets both paths, and any pair consisting of one edge from
each path forms such a cut. Cuts of the cycle extend by keeping
each attached tree on the side of its root.

Put $k=z/s$. Sum out the attached paths and divide $zF(z)$ by
$(f_*g_*)^{4r}$. The resulting sum on the eight vertices has weights
$p(x)=(f(x)/f_*)^{2r}$ at $0,0'$ and $q(x)=(g(x)/g_*)^{2r}$ at $1,3$.
Write $\mathcal F_{p,q}(k)$ for this sum. Until we substitute the
path counts, $p,q$ can be any nonnegative functions of maximum one.

First omit both $01$ and $23$. The short path must be complete.
Omitting $j\ge1$ cycle edges gives $j$ components and a factor
$(-1)^{j-1}k^j$ by~\eqref{eq:sub}. Summing over the choices of
the optional edges $12,34$ gives
\[
 -k^2(\one_{\{x_1\le x_2\}}-k)(\one_{\{x_3\le x_4\}}-k).
\]
The sum factors over $(0,w,4,3)$ and $(0',w',2,1)$. The duplicated
short path makes the factors equal. Define
\[
 A=\sum_{x\le t\le v,\ y\in Q}p(x)q(y),\qquad
 B=\sum_{x\le t\le v,\ y\in Q}p(x)q(y)\one_{\{y\le v\}} .
\]
The sum is $-k^2(B-kA)^2$. We have $A\ge1$ by choosing $x=t=v$
maximizing $p$ and independently $y$ maximizing $q$. Since
$B/A\in[0,1]$, for at least
one of $z=\epsilon,\epsilon/2$ the distance from $k$ to $B/A$ is at
least $\epsilon/(4s)$, so the sum is at most
$-\epsilon^4/(64s^4)$.

Every other selection requires success on $01$ or $23$. In the
latter case the mandatory bridges give $x_{0'}\le x_2\le x_3$.
Thus either $p(x_0)q(x_1)$ or $p(x_{0'})q(x_3)$ is bounded by
$\max_{x\le y}p(x)q(y)$. The other weights and powers of $k$ are
at most one, including the factor $k$ for the complete cycle.
There are at most $2^6$ cycle selections and $s^8$ assignments.
Thus for any $0<\epsilon\le1/16$ we have
\begin{equation}\label{eq:four}
 \min_{z\in\{\epsilon/2,\epsilon\}}\mathcal F_{p,q}(z/s)
 \le -\frac{\epsilon^4}{64s^4}+64s^8\max_{x\le y}p(x)q(y).
\end{equation}
For the attached paths the maximum is at most $(4/9)^{2r}$
by Lemma~\ref{lem:gap}. Since $(4/9)^{2r}=(2/3)^{4r}$,
the fourth power of the strict inequality in~\eqref{eq:uniform}
makes the right side negative. The four sites add $16r$ vertices
in total. Positivity at zero gives the required roots.
\end{proof}
\head{Bounding a positive uniform shift}
No shift $a>1$ is uniform, even for an antichain. For $C$, one edge
gives $C(z)=1-z$, and $C(a-X)$ has negative constant coefficient.
For $F$ use two
identity-gain paths between a common source and sink, of lengths
$m$ and two, with even $m\ge4$. Summing over the missing edges of
one path while the other is complete in \eqref{eq:sub} gives
\begin{equation}\label{eq:cycle}
                F(z)=\sum_{j=0}^{m-1}(1-z)^j+(1-z).
\end{equation}
The term of degree $m-2$ in $F(a-X)$ has coefficient
$1+(m-1)(1-a)$, negative for large even $m$ when $a>1$.

\head{Conclusion of Theorem~\ref{th:ordered}}
The sign at zero is positive, so shift zero always works. Suppose
that $Q$ is an antichain satisfying both conditions. Then shift one
works by \eqref{eq:strong}, and $P(1-X)$ is a nonzero polynomial
with nonnegative coefficients. Evaluating it at $X=1-z>0$ proves
positivity for $0\le z<1$.

In all failure cases, for every $\epsilon>0$ some
input has a negative value at a point $z\in(0,\epsilon)$. Continuity
gives a root between zero and that point, since $P(0)>0$. A proposed
shift $a>0$
would fail on taking $\epsilon=a$ and evaluating at $X=a-z$.
Each construction satisfies the stated
restrictions on the inputs. This proves the theorem.
\hfill$\square$

\head{Why the answer is the same at the two levels}
At one level every arc subset is available. The only change in
the positive proof at minus one is removal of faces on the boundary
of the arc cone. Both link polynomials have nonnegative coefficients.
For the converse an ordinary edge subtracts a multiple of the
mean. A square with two directed paths does the same for the dijoin sum.
This accounts for the identical criterion.

\head{Transitive actions}
If the action is transitive, the spin poset is an antichain:
iterating a strict pair within an orbit would create a strict cycle.
In a transitive action the point stabilizers are conjugate, and
conjugate stabilizers forming a chain all coincide. There is then a
single point stabilizer, the action kernel. Both conditions hold, so
shift one is uniform, and the action is regular after quotienting by
the kernel.

\sect{How close to zero can a root be?}\label{sec:rate}
Fix a spin poset $Q$ and its action. For $P=C$ or $F$ consider all
connected inputs on at most $N$ vertices, with arbitrary gains.
Write $a_P(N)$ for the largest shift admissible for all these
inputs, $\rho_P(N)$
for the smallest positive root and $r_P(N)$ for the smallest
modulus of any complex root. All refer to the normalized
polynomials~\eqref{eq:CF}, with the factor $z$ removed.

For $N\ge4$ all three quantities are finite. An identity edge
for $C$ and an identity square for $F$ give linear polynomials with
positive roots. For the square the minimum dijoins are the two
complete paths of length two. The admissible shifts form a closed
interval unbounded below, since decreasing the shift replaces $X$ by
$X+\delta$ for some $\delta>0$ and adds nonnegative terms. A shift
larger than a positive root
would give a nonzero polynomial with nonnegative coefficients
vanishing at a positive argument. Thus $a_P(N)\le\rho_P(N)$.

\head{Why the degree bound matters}
The paths in Proposition~\ref{prop:uniform} give an estimate valid
even when the target changes with $N$. Their attachment vertices,
however, have growing degree. For fixed $Q$ we can replace these
paths by binary trees. We prove the resulting rates in
Sections~\ref{sec:lower}--\ref{sec:binary} and complete the complex
root estimates below. Section~\ref{sec:two} explains why paths and
cycles alone cannot give the same conclusion for every $Q$.

\newpage
\begin{main}[Rates]\label{th:rate}
The following estimates hold for each model as $N\to\infty$.
Implicit constants may depend on the fixed spin poset and action.
Here $E_N$ denotes $\exp(-\Theta(N))$.
\begin{center}\small\upshape
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}lcc@{}}
\toprule
Fixed target & Each of $a_P(N),\rho_P(N)$ & $r_P(N)$\\
\midrule
Antichain satisfying both stabilizer conditions & $\Theta(1)$ & $\Theta(1/N)$\\
Failing antichain, one minimal stabilizer & $\Theta(1/N)$ & $\Theta(1/N)$\\
Several minimal stabilizers in an antichain & $E_N$ & $E_N$\\
A strict pair in $Q$ & $E_N$ & $E_N$\\
\bottomrule
\end{tabular}
\end{center}
The same estimates hold if the inputs are restricted to bipartite
cacti of maximum degree at most three in which no arc admits
an alternate directed path. A cactus is a
graph in which no edge belongs to two distinct simple cycles.
For the last row, the upper bounds use identity gains on a tree
for $C$ and a graph with one six-cycle for $F$.
\end{main}

\noindent
In the first row the shift and the positive root are at least one.
An identity edge gives $C(z)=1-z$ and an identity square gives
$F(z)=3-2z$.

\begin{cor}[Reconstruction and positive roots]\label{cor:trade}
If $Q$ distinguishes an input from its reversal at a scalar
allowed in Theorem~\ref{th:dual}, then for that fixed $Q$ both $\rho_C(N)$
and $\rho_F(N)$ are $\exp(-\Theta(N))$, even on reduced bipartite
cacti of maximum degree three with identity gains. This holds in particular for every
single target reconstructing all inputs up to any bound $N_0\ge3$.
\end{cor}
\begin{proof}
Every antichain admits an equivariant order reversal. The hypothesis
therefore forces a strict pair by Theorem~\ref{th:dual}.
Apply the last row of Theorem~\ref{th:rate}, whose upper witnesses
use identity gains. For the last assertion use the nonisomorphic
orientations in Figure~\ref{fig:fork}.
\end{proof}
Here $N_0$ is fixed before $N$ tends to infinity. To control the
roots within the reconstruction range itself, we must also track
the target size, as in Section~\ref{sec:range}.

\subsection{Lower bounds from the coefficients}\label{sec:lower}

On a single input put $P(-X)=\sum_{j=0}^d c_jX^j$, $d=n-1\ge1$.
If a number $\eta>0$ satisfies
\begin{equation}\label{eq:rate}
       \eta(j+1)c_{j+1}\ \le\ (d-j)c_j\qquad (0\le j<d),
\end{equation}
then $\eta/d$ is an admissible shift. Indeed the coefficient of
$X^i$ at shift $a=\eta/d$ is the alternating sum
$\sum_{j\ge i}(-1)^{j-i}\binom ji c_j a^{j-i}$.
Successive magnitudes are nonincreasing by \eqref{eq:rate}, since
$(d-j)/(d(j+1-i))\le1$. This also handles a zero coefficient,
because \eqref{eq:rate} then forces all later coefficients to vanish.

The same estimate excludes complex roots from a disk. Put
$R=\eta/d$. The numbers $a_j=c_jR^j$ decrease
weakly. This is the elementary Enestr\"om--Kakeya bound. Indeed,
\[
 (1-w)P(-Rw)=a_0-\sum_{j=1}^d(a_{j-1}-a_j)w^j-a_dw^{d+1}.
\]
For $|w|<1$ the subtracted terms together have modulus less than
$a_0$. Thus $|z|<R$ contains no zero. Constants are harmless.

\head{One smallest stabilizer}
For an antichain suppose the unique minimal point stabilizer is
$H$. It is contained in every point stabilizer by finiteness.
It equals the action kernel, and the fraction $\theta$ of spins with
stabilizer $H$ is positive. We prove \eqref{eq:rate} with
$\eta=\theta$, even if the remaining stabilizers are incomparable.

A forest of positive weight in $c_{j+1}$ has $j+2$ components.
For each adjacent pair of components add their least joining edge.
There are at least $j+1$ choices by connectedness.
Membership in $\DD$ persists. There can be no new active edge.
Such an edge would have to join this same pair and be smaller
than the one added. All earlier witnessing paths remain unchanged.

Every component of positive weight admits every root spin with
stabilizer $H$. Every active test in such a component excludes
fixed spins of a group
element outside $H$, since an element of $H$ would make the
component weight zero. Transport preserves the class of spins with
stabilizer $H$. Thus if the original weight is positive, the merged
component has weight at least $\theta$. The old pair of weights
has product at most one. Other factors do not change, so the new
forest has weight at least $\theta$ times the old one.
Each new forest can arise by at most $d-j$ edge deletions in
reverse. Summing proves \eqref{eq:rate}. For the one-spin counts
$b_j=[X^j]P_0(-X)$ this gives \eqref{eq:rate} with $\eta=1$.

\head{An exponential lower bound for all spin posets}
We claim $b_j\le c_j\le (2\mathrm e s)^n b_j$, with
$\mathrm e=\exp(1)$. For the lower bound every forest counted by $b_j$ stays
eligible when its edges hold by equality. Its contribution is at least one.

For the other direction fix a component partition. Membership in
$\DD$ depends only on this partition. On each part $V'$ the
forest is a spanning tree of the induced graph. A broken path
in the forest and its closing edge must lie in the same part.
Thus ordinary admissible tree counts multiply over the parts.
On the spin side the contribution per forest is at most $s^n$,
since there are only $s^n$ assignments in~\eqref{eq:counts}.

For a connected induced graph on $h$ vertices write $\tau$ for its
tree count and $\beta$ for its count of trees with no broken circuit.
The latter is independent of the order by the broken-circuit
cancellation over connected spanning subsets. If the degrees are
$D_v$, then $\tau\le\prod_v(1+D_v)$ by orienting each tree toward
a fixed root and recording parents. We show
$\prod_v(1+D_v)\le(2\mathrm e)^h\beta$.

Order the vertices uniformly at random and let $k_v$ count earlier neighbors.
Order edges by increasing later endpoint, breaking ties arbitrarily.
Choose at most one edge to an earlier neighbor at each vertex.
These choices give $\prod_v(1+k_v)$ different forests containing
no broken circuit. On any cycle the two edges at the last vertex
both remain after the least edge is removed. Every such forest
extends to an ordinary no-broken-circuit tree by the first-basis
argument of Lemma~\ref{lem:link}. Hence this product is at most
$2^{h-1}\beta$. Since $k_v$ is uniform from zero to $D_v$,
\[
 \E\log(1+k_v)=\frac{\log((D_v+1)!)}{D_v+1}
                   \ \ge\ \log(1+D_v)-1
\]
by integration. Sum over the vertices and exponentiate.
This proves the claimed tree bound, including singleton parts.
Multiplication and summation over partitions give the coefficient
bound. Using \eqref{eq:rate} for $b_j$ proves it for $c_j$ with
$\eta=(2\mathrm e s)^{-n}$. This gives the exponential lower bound.

For antichains we can take $\eta=(2\mathrm e)^{-n}$ because
each forest has weight at most one by~\eqref{eq:forest}.
These bounds also apply to the minimum over all orders $n\le N$,
with $d$ replaced by $N-1$ and the exponential factors evaluated
at $N$. The constant polynomial for $n=1$ imposes no restriction.

\subsection{Small positive roots}\label{sec:small}

\head{The inverse linear upper bound}
For a failing antichain use the negative test from
Lemma~\ref{lem:test}. Fix $t$ giving a strict negative limiting value.
Keep the attachment multiplicity $k'$ fixed and take chains of length
$l$ at $z=B/l$ for a fixed positive real $B$. As $l$ tends to
infinity the scaled chain operators tend respectively to
\[
           R+\exp(-B)\Pi,\qquad R+\exp(-2B/3)\Pi .
\]
Each normalized attachment factor tends to one at a moved spin
and $(3/4)^{k'}$ at a fixed spin for the element being tested.
Taking $B,k'$ sufficiently large but finite therefore makes the
limit negative. For all large $l$ the graph has a root below $B/l$
and a number of vertices linear in $l$. Choosing the largest $l$
that fits within $N$ proves the upper bound.

\head{The strict-pair upper bound}
With $r=\lfloor(N-8)/16\rfloor$ and $\epsilon=16s^3(2/3)^r$,
Proposition~\ref{prop:uniform} gives the last row for fixed $Q$
and large $N$ without a degree restriction. We retain this estimate
because it also applies when $Q$ varies in Section~\ref{sec:range}.
To bound the degree we will use a different estimate for fixed $Q$.
\subsection{Degree three for antichains}\label{sec:degree3}
Only the upper bounds need new witnesses. All graphs in this
subsection are
made of bridges and even cycles, meeting at single vertices in a
tree of blocks. Every square is oriented as two directed paths
of length two from one source to one sink. Each bridge can be
oriented arbitrarily. No directed cycle or alternative path for
an arc is created. These properties also hold for the two-path
cycles in~\eqref{eq:cycle}. So all these graphs are bipartite
cacti in which no arc admits an alternate directed path.

\head{Replacing an articulation vertex}
To lower the degree at a vertex, split the incident blocks among
the leaves of a tree of maximum
degree three, one leaf per block. At the leaf a square contributes
two incident edges and the tree contributes one. Use identity gains
on the new bridges. The size cost is linear in the number of blocks
incident at the old vertex.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line width=.73pt,draw=teal]
\foreach \sx in {-1,1}{
 \foreach \sy in {-1,1}{
  \draw (0,0)--(.77*\sx,.07*\sy)--(.93*\sx,.60*\sy)--(.16*\sx,.53*\sy)--cycle;
  \draw[ink] (5+.49*\sx,0)--(5+1.12*\sx,.36*\sy);
  \draw (5+1.12*\sx,.36*\sy)--(5+1.61*\sx,.13*\sy)--(5+2.10*\sx,.36*\sy)--(5+1.61*\sx,.59*\sy)--cycle;
  \fill[ink] (5+1.12*\sx,.36*\sy) circle(1.4pt);
 }}
\draw[ink] (4.51,0)--(5.49,0);
\foreach \x in {0,4.51,5.49}{\fill[ink] (\x,0) circle(1.6pt);}
\draw[ink,-{Stealth[length=2.2mm]}] (1.52,0)--(2.49,0);
\node[font=\sffamily\footnotesize,text=ink] at (0,-.94) {One vertex of degree eight};
\node[font=\sffamily\footnotesize,text=ink] at (5,-.94) {A tree of identity bridges};
\end{tikzpicture}
\end{center}
For $F$, every bridge must belong to a dijoin. It enforces equality
of transported spins and acts as the identity on the conditional
message. The sign and the exponent of $z$ are unchanged because
contracting the bridge decreases both $n$ and $|J|$ by one and
preserves $c(J)$. Hence the replacement preserves the polynomial
exactly. This applies even to the long strings of squares.

For $C$, the identity bridge acts as $I-z\Pi$, where $\Pi$ takes
the mean. It tends to $I$ as $z$ tends to zero. In the inverse linear
construction the marks and the underlying star are fixed before
$l$ grows. The long paths of ordinary edges need no splitting.
Thus only a fixed number of new bridges is used. At $z=B/l$ the
strict negative limit is unchanged.

\head{Exponentially small roots}
Let $H,K$ be two distinct minimal point stabilizers, and let $u,v$
be the fractions of spins having these stabilizers. A mark for $H$
uses $r$ squares for every $g\notin H$, as in the construction of
$M_{\Gamma\setminus H}$.
Divide each square by $\alpha_C(z)$ or $\alpha_F(z)$ as appropriate. On $0<z<1$ each normalized
factor is in $[0,1]$. Their product equals one on spins with stabilizer $H$ and is at most
$\epsilon=(3/4)^r$ elsewhere, since a different point stabilizer
cannot be contained in $H$. Use the analogous mark for $K$.

For $F$, join the two marks by an identity square. Its operator is
$3I-2z\Pi$, so the normalized value is at most $3\epsilon-2zuv$.
Split the vertices as above. For $C$, put all the individual squares
at leaves of two trees joined by a central bridge. Use $m=O(r)$
bridges in total. Expand their operators as $I-z\Pi$. A subset $S$
of bridges using the mean contributes $(-z)^{|S|}$ times a product of
component averages in $[0,1]$, because deleting $S$ separates the
root choices. The empty subset contributes at most $\epsilon$ and
the central bridge alone contributes at most $-zuv$. Every other
singleton is nonpositive. Hence the normalized value is at most
\[
  \epsilon-zuv+\sum_{j=2}^{m}\binom mj z^j
  \ \le\ \epsilon-zuv+(mz)^2\ee^{mz}/2 .
\]
At $z=2\epsilon/(uv)$ both bounds are negative for large $r$.
The number of vertices is $O(r)$, giving the required rate.

\subsection{Binary trees for a fixed spin poset with a strict pair}\label{sec:binary}
Fix $Q$ containing a strict pair and use identity gains. In
Proposition~\ref{prop:uniform}, many two-edge paths at one vertex
favor an extreme spin. A binary tree achieves the same effect with
two children per vertex. We need the concentration to be exponential
in the number of vertices, which is exponential in the height.

Direct a full binary tree of height $h$ toward its root. Let $a_h(x)$
count assignments satisfying all arcs with root spin $x$. Define
$b_h(x)$ by reversing every arc. Then $a_0=b_0=\one$ and
\[
 a_{h+1}(x)=\left(\sum_{y\le x}a_h(y)\right)^2,\qquad
 b_{h+1}(x)=\left(\sum_{y\ge x}b_h(y)\right)^2 .
\]
Write $A_h=a_h/\norm{a_h}$ and $B_h=b_h/\norm{b_h}$.

\begin{lem}[Concentration at the root]\label{lem:concentration}
For some $\gamma>0$ depending only on $Q$, all sufficiently large
$h$ and every $x\le y$ satisfy
$\min(A_h(x),B_h(y))\le\exp(-\gamma 2^h)$.
\end{lem}
\begin{proof}
For each strict pair $x<u$ we prove $a_h(u)/a_h(x)\ge\exp(c2^h)$ eventually
for some $c>0$. Induct on the size of the lower set of $x$. Put
$\delta_h=\sum_{v<x}a_h(v)/a_h(x)$. This tends to zero by the
induction hypothesis and is zero for minimal $x$. For
$r_h=a_h(u)/a_h(x)$, monotonicity gives $r_h\ge1$. The recursion
and $\sum_{y\le u}a_h(y)\ge a_h(x)(1+r_h-\delta_h)$ give
\[
 r_{h+1}\ge\left(\frac{1+r_h}{1+\delta_h}\right)^2
 \ge \tfrac{16}{25}(1+r_h)^2
 \quad\text{once }\delta_h\le1/4 .
\]
Hence $r_{h+1}\ge(64/25)r_h$. Once $(16/25)r_h>1$, this rescaled
quantity at least squares at each step. This proves the induction.
The dual argument applies to $b_h$. For $x\le y$, either $x$ is
nonmaximal or $y$ is nonminimal, except when $x=y$ is isolated.
An isolated point has both counts one, while a strict pair forces
both maxima to grow at the stated rate. Take the minimum over the
finitely many constants.
\end{proof}

\head{One level}
Call a tree \emph{inward} when its arcs point toward the root, as
for $a_h$, and \emph{outward} when they point away, as for $b_h$.
Join the roots of two such trees by an arc directed from the root
of the inward tree to the root of the outward tree. As in
Proposition~\ref{prop:uniform}, $sC(z)$ is the sum over spins of
the product of $\one_{\{x\le y\}}-z/s$ over the arcs.
For $0\le z\le1/2$ put
\[
 T_z f(x)=\sum_{y\le x}f(y)-(z/s)\sum_y f(y).
\]
Starting from $\one$, update $f$ to $(|T_z f|/\norm{T_z f})^2$ pointwise.
The two children give the square. After $h$ steps this yields the
normalized conditional weight $A_{h,z}$ at the first root. The dual
operator gives $B_{h,z}$ at the second. At zero these are $A_h,B_h$.

Each update acts on nonnegative functions of maximum one. At a
maximizer of $f$, $T_z f$ is at least $1-z$, so normalization is
valid. For any two such functions,
$\norm{T_z f-T_0g}\le s\norm{f-g}+z$. Taking absolute values
and normalizing costs at most a factor four by the triangle
inequality. Squaring on $[0,1]$ costs at most a factor two.
Iterating and stopping before the last square gives, for $K=16(s+1)$,
\[
 \norm{\sqrt{A_{h,z}}-\sqrt{A_h}}\le K^h z,\qquad
 \norm{\sqrt{B_{h,z}}-\sqrt{B_h}}\le K^h z.
\]
The sign of $C(z)$ is the sign of
\[
 \sum_{x\le y} A_{h,z}(x)B_{h,z}(y)
 -\frac zs\sum_x A_{h,z}(x)\sum_y B_{h,z}(y).
\]
Set $z=\exp(-\gamma 2^h/3)$. By Lemma~\ref{lem:concentration} the
first term is at most $s^2(\exp(-\gamma 2^h/2)+K^h z)^2=o(z)$.
The subtracted term is at least $z/s$. Hence $C(z)<0$ for large $h$.

\head{Minus one level}
Return to Figure~\ref{fig:leaves}. Replace each collection of
incoming paths at $0,0'$ by one inward tree of height $h$ with a
new arc from its root to the attachment site. Use the reverse
construction at $1,3$. These four sites now have degree at most
three. The two bridges into $2$ make a further attachment there
unnecessary. Every tree edge and every attaching arc is compulsory
in a dijoin. Summing over the tree spins thus gives the normalized
weights $p=\sqrt{A_{h+1}}$ at $0,0'$ and $q=\sqrt{B_{h+1}}$ at $1,3$.
For example, the unnormalized inward weight at $x$ is
$\sum_{y\le x}a_h(y)$.

By Lemma~\ref{lem:concentration}, $\max_{x\le y}p(x)q(y)$ is
at most $\exp(-\gamma 2^h)$. Take $\epsilon=\exp(-\gamma 2^h/8)$.
In~\eqref{eq:four} the $O(\epsilon^8)$ error is smaller than the
negative term of order $\epsilon^4$ for large $h$. Thus $F$ is
negative at one test point. Both polynomials are
positive at zero. The orders of the two graphs are $2(2^{h+1}-1)$
and $8+4(2^{h+1}-1)$ respectively. Taking the largest $h$ allowed
by $N$ gives $2^h=\Theta(N)$ in both cases. This proves the
degree-three upper bounds for the last row of Theorem~\ref{th:rate}.

\subsection{The remaining complex roots}
In every case where the uniform shift is zero the positive examples
already give the required upper bounds on $r_P(N)$. It remains to
treat the first row.

For $N\ge3$, shift one gives the stronger lower bound
$r_P(N)\ge\sin(\pi/(N-1))$. If $|z|$ is smaller, then
$|\arg(1-z)|<\pi/(N-1)$. The nonzero terms in the expansion
in powers of $1-z$ lie in a common open half-plane through zero,
so cannot sum to zero.

Take paths of lengths $m$ and two from one source to one sink,
where $m\ge4$ is even. This is an identity-gain cycle on $m+2$
vertices. For $C$ the ordinary cycle formula gives the root
$1-\exp(2\pi\ii/(m+1))$. For $F$ \eqref{eq:cycle} gives $F_m(z)=\sum_{j=0}^{m-1}(1-z)^j+1-z$, hence
\[
  (w/m)F_m(w/m)=1-(1-w/m)^m+(w/m)(1-w/m)\ \longrightarrow\ 1-\ee^{-w}.
\]
Convergence is locally uniform. The limit has a simple zero at
$2\pi\ii$. On a small circle around it, Rouch\'e's theorem gives
a zero $w_m\to2\pi\ii$. These zeros are away from $w=0$, so $w_m/m$
is a zero of $F_m$. Taking the largest admissible even $m$ proves
$r_P(N)=O(1/N)$. An identity edge gives $C(z)=1-z$ and an identity square
gives $F(z)=3-2z$, bounding the positive roots.

This proves Theorem~\ref{th:rate}. The same witnesses show that
restricting Theorem~\ref{th:ordered} to these cacti preserves the
largest uniform shift in every case.\hfill$\square$

\subsection{What changes in degree two}\label{sec:two}
For each model, three is the smallest degree bound guaranteeing
exponentially small positive roots for every fixed target with a
strict pair. To see which targets allow degree two, split $Q$ into
components $Q_i$ of its comparability graph, whose edges join
distinct comparable points. Let $H_i(P)$ count weakly increasing maps
along the arcs of an oriented path $P$ into $Q_i$ with identity
gains. A component \emph{dominates the path counts} if, for some
constant $K$ and every oriented path $P$,
\[
                      \sum_j H_j(P)\le K H_i(P).
\]
If such a component exists, the modulus of every root in either
model has an inverse polynomial lower bound on connected inputs
of maximum degree two, even with arbitrary gains. This includes
every spin poset with connected comparability graph. Otherwise there are exponentially
small positive roots on paths for $C$ and even cycles for $F$.
Appendix~\ref{app:two} proves both statements.

\head{The smallest example}
Take a three-point chain and, disjoint from it, two incomparable
minima below two incomparable maxima. Let $Z$ be the matrix
$(\one_{\{x\le y\}})$ on one component. The number of assignments
on a path with $k$ repetitions of $m$ forward and $m$ backward
edges is the sum of the entries of $(Z^m(Z^m)^\tr)^k$. Its
$2k$-th root tends to the Euclidean operator norm $\twonorm{Z^m}$,
since the sum of entries of a nonnegative matrix is between its
norm and its dimension times its norm.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.69cm]
\draw[teal,line width=1.1pt] (0,0)--(0,2);
\foreach \y in {0,1,2}{\fill[teal] (0,\y) circle(2.3pt);}
\foreach \x in {2,3.3}{\foreach \u in {2,3.3}{
  \draw[rust,line width=.9pt] (\x,.24)--(\u,1.76);}}
\foreach \x in {2,3.3}{\foreach \y in {.24,1.76}{\fill[rust] (\x,\y) circle(2.3pt);}}
\node[below,font=\small\sffamily,text=teal] at (0,-.18) {Three-chain};
\node[below,font=\small\sffamily,text=rust] at (2.65,-.18) {Two levels};
\node[anchor=west,text=ink] at (5,.8) {
\begin{tabular}{@{}lcc@{}}
& $\twonorm{Z}$ & $\twonorm{Z^4}$\\[2pt]
\textcolor{teal}{Three-chain} & $\le26^{1/4}$ & $\ge10$\\[2pt]
\textcolor{rust}{Two levels} & $1+\sqrt2$ & $4+\sqrt{17}$
\end{tabular}};
\end{tikzpicture}
\end{center}
For the chain, $\operatorname{tr}((ZZ^\tr)^2)=26$ and the top-right
entry of $Z^4$ is $10$. For the two-level order, $Z^m$ acts on
the normalized constant vectors of the two levels by the matrix
$\left(\begin{smallmatrix}1&2m\\0&1\end{smallmatrix}\right)$
and on their orthogonal complement by the identity. Thus alternating
edges favor the two-level order, while runs of four favor the chain.
Neither component dominates. Appendix~\ref{app:two} shows that
seven spins are necessary.
\sect{Proportional color counts in gain-graph coloring}\label{sec:rays}
We return to the equality test, where the spins form an antichain.
Here the one-level polynomial is
independent of how the underlying gain graph $\Phi$ is oriented,
provided gains are inverted on reversal. The notation
$C,F$ will continue to distinguish one outer level from evaluation
at minus one, where orientation does matter.

Fix a finite group $\Gamma$ and a conjugation-invariant probability
law $\nu$ on its subgroups. For $L\le\Gamma$ put
$u(L)=\pr_{H\sim\nu}(L\subseteq H)$. Take a connected simple gain
graph with $n$ vertices. For an edge set $J$, use all components
of $(V,J)$, including isolates. Let $L_A$ be the subgroup generated
by gains of closed walks in component $A$ based at one vertex.
Changing the base vertex conjugates $L_A$. With $\DD$ as
in~\eqref{eq:sub}, replace $N(J)/s^{c(J)}$ by a product over
components and set
\[
 P_\nu(z)=\sum_{J\in\DD}(-1)^{n-1+|J|}z^{c(J)-1}
                   \prod_{A\ {\rm component\ of}\ (V,J)}u(L_A).
\]
Write $C_\nu,F_\nu$ for the two choices. An actual spin antichain
gives this formula by taking the law of the stabilizer of a uniform
spin. In particular we now allow irrational masses.

Choose one representative $T$ of each conjugacy class of subgroups.
The transitive right set $T\backslash\Gamma$ has size $s_T=[\Gamma:T]$.
Give it the weight $\nu([T])$. Its point stabilizer under a uniform
spin is uniform on the conjugacy
class $[T]$. Put $b_T=\nu([T])/s_T$. Then $\sum_T s_Tb_T=1$.
Zaslavsky's grand chromatic polynomial satisfies
\[
 C_\nu(z)=\frac{(-1)^{n-1}}{z}
       \chi_{\Phi,\Gamma}\big((zb_T)_T\big).
\]
The contribution from a component $A$ to the unnormalized count is
\[
  z\sum_T b_T|\operatorname{Fix}_{T\backslash\Gamma}(L_A)|=z u(L_A).
\]
This is the fixed-set formula of Zaslavsky~\cite[Theorems 4.1
and 4.2]{Z}. Every nonzero nonnegative ray can be normalized this
way. The coordinate $z$ is total palette size. For rational $b_T$,
a common multiple produces a finite spin set.

\begin{cor}[Real rays]\label{cor:rays}
Theorems~\ref{th:ordered} and~\ref{th:rate} hold for $C_\nu,F_\nu$
with the antichain conditions applied to the support of $\nu$.
Use the mass $\nu(H_i)$ in place of each multiplicity $m_i$.
\end{cor}
\begin{proof}

Rational laws are dense among the invariant laws on a fixed support.
Every finite forest formula in Section~\ref{sec:links} uses, in each component, a
random root subgroup $H$ and tests of the form $g\notin H$. Transport only
conjugates $H$. Thus each formula is polynomial in the probabilities
and continues to hold for real laws. This includes the forest weights
as probabilities in $[0,1]$, shift zero and $P_\nu(0)\ge1$.

For a chain all supported subgroups are normal. The proof of
\eqref{eq:mixed} applies directly with $p_i=\nu(H_i)$. Likewise
the one-minimum merge bound uses the mass of that subgroup and
the general antichain estimate of Section~\ref{sec:lower} is
independent of the size of the spin set.

For necessity, taking limits of negative examples on changing
graphs would not suffice. Instead perform the construction of
Section~\ref{sec:negative} on the probability space of subgroups.
A spin is now a random subgroup $H$ with law $\nu$.

The mark for $g$ tests $\one_{\{g\in H\}}$ and the transfer along
identity blocks uses the mean $\Pi$ under $\nu$. For incomparable $H,K$,
choose $g\in H\setminus K$ and $h\in K\setminus H$. Conditional on
$gh$ absent, at most one of $g,h$ is present, so the indicators of
absence of $g,h$ have negative
covariance. Their complementary events are disjoint and both have
positive mass. For a failed chain inequality, the previous prefix
has conditional probability $q>1/2$ in the new prefix and third
centered moment $q(1-q)(1-2q)<0$. Each prefix is specified by
excluding the elements outside its largest subgroup.

Fix the number of internal marks to preserve the strict sign, then
fix the repetition count and the constant in $z=B/l$ sufficiently
large, then let the chain length $l$ grow. This gives the inverse linear upper bound. For several minimal
subgroups use the disjoint marks of Section~\ref{sec:degree3}.
The degree-three reductions apply verbatim, as does the cycle
calculation for complex roots.
\end{proof}

\subsection{An exact threshold for the total chromatic polynomial}
Take a nontrivial finite gain group. A fraction $\alpha$ of the
colors are fixed by the whole group. The others occur in regular
orbits. For $0\le\alpha\le1$ the law assigns masses $1-\alpha$
and $\alpha$ to the trivial and full subgroups. The factor $u(L_A)$
is one on a balanced component and $\alpha$ otherwise. Thus with
$b(J)$ balanced components we get
\[
 C_\alpha(z)=\frac{(-1)^{n-1}}{z}\,
 \widetilde\chi_\Phi(z,\alpha z),\qquad
 \widetilde\chi_\Phi(q,t)=\sum_{J\subseteq E}(-1)^{|J|}q^{b(J)}t^{c(J)-b(J)} .
\]

This is the total chromatic polynomial~\cite[Example 5.3 and
Proposition 5.4]{Total}. All fixed colors scale with $z$. Keeping
one zero color for each palette gives $\widetilde\chi_\Phi(z,1)$,
a different specialization.

\begin{cor}
The uniform shift is one exactly for
$\alpha\in\{0\}\cup[1/2,1]$. For $0<\alpha<1/2$ positive roots
approach zero at inverse linear order. This holds also for the
dijoin sum. For an involution swapping $a\ge1$ pairs and fixing $f$
spins the first case means $f=0$ or $f\ge 2a$.
\end{cor}
\noindent
This follows by discarding zero masses before applying the chain
test. Here is an explicit witness giving more than an order bound.

\head{A unique small positive root on three arms}
Attach a square with one nonidentity gain at the end of each arm
of a three-arm star, as in Section~\ref{sec:example}. Use $l$
identity edges per arm for $C$, or $l$ identity squares through
opposite middle vertices for $F$. Put
\[
 (\kappa,A(z))=\begin{cases}
 (1,\,4-6z+4z^2-z^3)& C,\\
 (2/3,\,4-2z)& F.
 \end{cases}
 \quad b_l(z)=(1-\kappa z)^l(A(z)-\alpha).
\]
After dividing by $3^{3l}$ for $F$ and by one for $C$, the value is
\[
 h(b_l(z)),\qquad
 h(b)=(1-\alpha)(b+\alpha)^3+\alpha(b-(1-\alpha))^3 .
\]
Indeed each arm preserves its centered part and multiplies its mean
by $(1-\kappa z)^l$. For $0<\alpha<1/2$, $h$ is strictly increasing,
$h(0)<0<h(1)$, with unique zero $b_*\in(0,1)$. On $[0,1]$, $b_l$
strictly decreases from $4-\alpha$ to a value tending to zero.
Thus for all large $l$ there is exactly one root $z_l\in(0,1)$.
It tends to zero since $b_l(\epsilon)\to0$ for every fixed
$0<\epsilon<1$. Taking logarithms at $b_l(z_l)=b_*$ gives
\[
 \lim_{l\to\infty} l z_l=\kappa^{-1}\log\big((4-\alpha)/b_*\big).
\]
This constant describes these graphs only. For example, with
$\alpha=1/3$, using $l=1$ for $C$ and $l=3$ for $F$ gives the
13- and 37-vertex examples in Section~\ref{sec:example}. The limit above is
taken with $\alpha$ fixed.
\clearpage
\sect{Reconstruction up to a fixed order}\label{sec:range}
In Corollary~\ref{cor:trade} the target stays fixed as the input
grows. We now let the target depend on $N$. How many spins are
needed to reconstruct all inputs on at most $N$ vertices and to
control the roots throughout that same range?

For the sharp estimate we specify a family of targets. Call $Y$
an \emph{ordered-row extension} of a spin poset $X$ if it is the
disjoint union of $X$ and an order with
$L$ rows of $W$ points each. All points in earlier rows lie below
all points in later rows. Each row is an antichain preserved by the
action. Write $S=LW$ and $s=S+|X|$. The row conditions at order $N$ are
\begin{equation}\label{eq:rows}
                      L\ge N^2,\qquad S\ge N|X|.
\end{equation}

\begin{main}[Simultaneous reconstruction and positivity]\label{th:range}
For every finite group $\G$ of order $q$, integer $N\ge2$ and real
$R>0$, there is a free $\G$-poset $Y$ with the following properties.
\begin{enumerate}
\item $I_{D,Y}(2)$ determines every input on at most $N$ vertices
up to switching and directed isomorphism.
\item For every connected input on at most $N$ vertices and both
$P=C_{D,Y},F_{D,Y}$, all coefficients of $P(R-X)$ through its
degree are strictly positive. Moreover, $P(z)\ne0$ whenever $|z|\le R$.
\end{enumerate}
One can take
\[
 |Y|\le 18(2^N-2)(1+R)+(Nq)^{O(1)}\big(1+\log(1+R)\big).
\]
Every free target with these properties has $|Y|>2R+q-2$.
Thus the minimum size has order $\Theta(1+R)$ for fixed $N,\G$.
For fixed $R,\G$ it is $2^{\Theta(N)}$. The exponential lower bound
holds even without freeness and with property 2 weakened to excluding
positive roots in $(0,R)$ for just one of $C,F$.

For fixed $R,\G$ one can take $|Y|=(1+o(1))R2^N$ as $N\to\infty$.
Among ordered-row extensions satisfying~\eqref{eq:rows} this is the
asymptotic minimum. Within that family, excluding positive roots
of $C$ in $(0,R)$ on a single directed path already gives the
matching lower bound.
\end{main}

The proof has two parts. We add rows to the target of
Theorem~\ref{th:scalar}. The number of rows controls the coefficients,
and their width preserves the code. For lower bounds we use
Proposition~\ref{prop:uniform} for arbitrary targets and a directed
path to measure the cost of the rows.

\subsection{Merging parts of a forest}
Assume~\eqref{eq:rows}. We compare consecutive coefficients by
merging two parts of a partition. Most assignments use distinct
rows when $L$ is large, so we first compare with a random ordering
of the vertices.

Recall that $\beta(H)$ counts spanning trees without broken
circuits, with value zero for disconnected graphs and one for a
single vertex. It is independent of the edge order. Adding edges
cannot decrease $\beta$. Order all new edges last, so no old
tree acquires a broken circuit.
For a nonempty vertex set $U$ define
\[
 w(U)=\frac1s\sum_{a:U\to Y}\beta(H_a),\qquad
 b(U)=\frac1{h!}\sum_{\sigma}\beta(H_\sigma),\qquad h=|U|.
\]
Here $H_a$ retains all successful arcs of $D[U]$ and $H_\sigma$
retains all arcs pointing forward in the ordering $\sigma$ of $U$.
We forget directions when taking $\beta$. Thus $b(U)$ compares the
success graphs with those of random orderings. Summing \eqref{eq:counts}
over the forests with a given component partition $\pi$,
$c_j=[x^j]P(-x)$ is the sum of $\prod_{U\in\pi}w(U)$ over partitions
$\pi$ into $j+1$ parts. For $F$ use only partitions with a part
crossing each directed cut. Indeed the cut condition depends only
on the components. Each forbidden path lies in one part, so the
choices of surviving trees on distinct parts are independent.

\begin{lem}\label{lem:row}
Put
\[
  \ell_N=1-\binom N2/L,\qquad
  u_N=\exp\!\left(\binom N2/L\right)+N|X|/S.
\]
For every $U$ with $1\le h\le N$ we have
\[
  \ell_N\frac{S^h}{s}b(U)\le w(U)\le u_N\frac{S^h}{s}b(U).
\]
\end{lem}
\begin{proof}
Assignments using distinct rows contribute
$W^h\binom Lh h! b(U)$ before division by $s$. This is at least
$\ell_N S^h b(U)$ since $\prod_{i=0}^{h-1}(1-i/L)\ge 1-\binom h2/L$.
For any assignment to the rows, sort by row and break ties in
a fixed topological order. All successful arcs point forward.
Thus the total from the rows is at most
$W^h\binom{L+h-1}h h! b(U)\le \exp(\binom h2/L)S^h b(U)$.
For assignments to $X$, the whole induced graph occurs in a
topological order, so their total is at most $|X|^h h! b(U)$.
Now $h!(|X|/S)^h\le (N|X|/S)^h\le N|X|/S$. Mixed assignments
have disconnected success graphs.
\end{proof}

For a fixed $U$, sum over unordered splits $U=A\sqcup B$ with
an edge between the parts. Choose one such arc per split and put
its tail part first. Concatenating orders of the two parts gives
an order in which the forward graph contains the two original
forward graphs joined by the chosen arc. Its $\beta$ is at least the product of theirs,
by monotonicity and multiplication across a bridge. Write
$i=|A|$. The resulting
order $\sigma$ and position $i$ determine the split and both input
orders, so no order is counted twice. At position $i$ they contribute at most
$\beta(H_\sigma)/(i!(h-i)!)=\binom hi\beta(H_\sigma)/h!$. Summing over $1\le i<h$ and applying
Lemma~\ref{lem:row} gives, with $\kappa_N=u_N^2/\ell_N\le18$,
\[
 \sum b(A)b(B)\le (2^h-2)b(U),\qquad
 \sum w(A)w(B)\le \frac{\kappa_N(2^h-2)}{s}w(U).
\]
For $n\ge2$ put $d=n-1$. Each contributing partition with $j+2$ parts has
at least $j+1$ adjacent pairs. Merging one preserves the cut
condition. Sum the split inequality in reverse over partitions
with $j+1$ parts. Since $(2^h-2)/(h-1)$ increases for $h\ge2$
and $\sum_{U\in\pi}(|U|-1)=d-j$, we get
\[
(j+1)c_{j+1}\le\frac{\kappa_N(2^N-2)}{s(N-1)}(d-j)c_j .
\]
Since $d\le N-1$, take $\eta=sd/(\kappa_N(2^N-2))$
in~\eqref{eq:rate}. Thus the following number is an admissible
shift and the radius of a root-free open disk about zero
\begin{equation}\label{eq:rowsradius}
                         \frac{s}{\kappa_N(2^N-2)} .
\end{equation}
If this exceeds $R$, the closed disk of radius $R$ is free of
roots. Translating from the larger shift to $R$ also gives strict
positivity through the degree, since the leading term alone then
supplies a positive contribution to every coefficient. For a single
vertex $P=1$.
\subsection{Keeping the scalar code}
\begin{proof}[Proof of the upper bounds in Theorem~\ref{th:range}]
Use the construction of Section~\ref{sec:repair} with a successful
choice of trials and $\lambda=1$. Denote its modulus $R_0R_1$ by
$K$ to avoid confusion with the radius $R$. We may enlarge the
digit width $B$ before choosing the markers. Use a threshold $D_0$
for the number of row points. For the explicit finite bound take
$D_0=18(2^N-2)(1+R)$. Set
\[
 U_0=pqK,\qquad T'=(N+1)T+(N^2+1)U_0+\lceil D_0\rceil .
\]
Choose $B$ by~\eqref{eq:width} with $T'$ in place of $T$, and
form the marked target $X$ with this width. We still have $|X|\le BT$.
Adjoin rows as above with
\[
 W=BU_0,\qquad
 L=\max\{N^2,\lceil NT/U_0\rceil,\lceil D_0/W\rceil\}.
\]
Make each row a union of free orbits. Then~\eqref{eq:rows} holds,
$S\ge D_0$ and $s\le D_0+B((N+1)T+(N^2+1)U_0)\le BT'$.
Since $T,U_0$ are polynomial in $N,q$, the width bound following
\eqref{eq:width} gives $B=O(N^2+N\log(q+1)+N\log(1+R))$.
This proves the stated finite size bound. The radius
in~\eqref{eq:rowsradius} is at least $1+R$.

An interval between distinct new rows has size $2+kW$, with $k$ the
number of intervening rows. Since $BK$ divides $W$, this size is
congruent to $2$ modulo $BK$. We assign the interval
no code and error two. Equal and incomparable pairs
still contribute errors one and zero. No interval in $X$ changes.
Thus~\eqref{eq:split} and the digit extraction~\eqref{eq:fold}
remain valid, since $s^N2^{3M}<2^B$. The maximum number of recorded
codes is still the arc count. At this maximum every nonisolated
vertex maps to $X$. Marker images still cancel modulo $p$, and
each isolate has $s\equiv|X|\pmod p$ choices since $p\mid W$.
Consequently the recovered $J_D(t)$ is unchanged. The original
integer still distinguishes isolate counts by the factor $s$
per isolate, including the edgeless case.

For the asymptotic upper bound fix $R,\G$ and repeat the same
construction with $D_0=\lceil(1+1/N)R2^N\rceil$. The digit width
is $O(N^2)$, so $W$ and $|X|$ have polynomial size. For large $N$,
$L=\lceil D_0/W\rceil$ grows exponentially. The bounds of
Lemma~\ref{lem:row} give $\kappa_N=1+o(1/N)$. Consequently
\eqref{eq:rowsradius} exceeds $R$, while
$s=D_0+O(W+BT)=(1+o(1))R2^N$. Decoding used only the width bound
and divisibility conditions, which still hold.
\end{proof}

\subsection{Lower bounds for arbitrary targets}
\begin{proof}[Proof of the general lower bounds in Theorem~\ref{th:range}]
For a free action every orbit is an antichain of size $q$.
Only points in different orbits can be comparable, so there are
at most $s+s(s-q)/2$ pairs $x\le y$. On an identity
edge $C(z)$ is the number of these pairs divided by $s$, minus
$z$. Hence $C(R)>0$ forces $R<1+(s-q)/2$, which is the first
assertion.

The exponential lower bound holds for every action.
Let $N\ge24$, $r=\lfloor(N-8)/16\rfloor$
and $\epsilon=\min(R,1/16)$. Any separating target must distinguish
the orientations in Figure~\ref{fig:fork} and thus has a strict pair.
Both witnesses of Proposition~\ref{prop:uniform} fit within $N$
vertices. Excluding positive roots in $(0,R)$ for either model
forces $8s^3(2/3)^r\ge\epsilon$, or equivalently
\[
                  |Y|\ge(\epsilon/8)^{1/3}(3/2)^{r/3}.
\]
Together with the upper bound this gives $2^{\Theta(N)}$ for
fixed $R,\G$. Nonnegative coefficients at shift $R$ suffice as
well, since then $P(R-X)>0$ for $X>0$.
\end{proof}

\subsection{A directed path determines the cost of the rows}\label{sec:rowpath}
Assume~\eqref{eq:rows}. Let $\rho_N$ be the first positive root
of $C$ on the directed path with $N$ vertices and
identity gains. We will show that this root exists for all
sufficiently large $N$ and that, uniformly over these targets,
\begin{equation}\label{eq:pathroot}
 \rho_N=\frac{s}{2^N}
   \left(\exp\!\left[\frac{(2/W-1)N^2}{4L}\right]+o(1)\right).
\end{equation}

\head{The Eulerian case}
For a word $a\in Y^N$ let $d(a)$ count positions with
$a_i\not\le a_{i+1}$. These are the graphical descents of Foata
and Zeilberger~\cite{FoZ} for the relation $\not\le$.
The product formula on a tree gives
\[
 sC(sx)=\sum_{a\in Y^N}(-x)^{d(a)}(1-x)^{N-1-d(a)}.
\]
Among words using $N$ distinct rows, each relative order occurs
$\binom LN W^N$ times. The sum over relative orders is
$(1-x)^{N-1}A_N(-x/(1-x))$, where $A_N(t)=\sum_{\pi\in S_N}
t^{\operatorname{des}(\pi)}$ is the Eulerian polynomial. By Dur\'an~\cite[Theorem 2]{Duran}
the zero of $A_N$ closest to the origin is asymptotic to $-2^{-N}$.
This explains the scale in~\eqref{eq:pathroot}. Repeated rows can
change the leading constant. We now include all assignments.

\head{Counting chains with repetition}
Let $H_h$ count weakly increasing words of length $h$ in $Y$.
Write $\alpha=(2/W-1)/L$. We claim uniformly for $1\le h\le N$ that
\begin{equation}\label{eq:chain}
             H_h=\frac{S^h}{h!}\left(\exp(\alpha h(h-1)/2)+o(1)\right).
\end{equation}
Words in $X$ contribute at most $|X|^h$, or at most
$h!/N^h\le 1/N$ in units of $S^h/h!$, by~\eqref{eq:rows}.
Let $B_h$ count such words in the rows alone, with $B_0=1$.
Each occupied row contributes one spin repeated a positive number
of times, the usual support count for multichains~\cite[\S3.12]{StanleyEC}.
Thus $B(t)=\sum_{h\ge0}B_ht^h=(1+Wt/(1-t))^L$ satisfies
\[
 (1-t)(1+(W-1)t)B'(t)=SB(t).
\]
Put $r_h=hB_h/(SB_{h-1})$. Comparing coefficients gives $r_1=1$
and, for $h\ge2$,
\[
 r_h=1+(h-1)\alpha+
       \frac{(W-1)(h-1)(h-2)}{S^2r_{h-1}} .
\]
Since $|\alpha|\le1/L$ and $L\ge N^2$, we have $r_h\ge1-1/N$.
Also $(W-1)/S^2\le 1/L^2$, so
$\log r_h=(h-1)\alpha+O(h^2/L^2)$ uniformly. Summing gives
$\log(h!B_h/S^h)=\alpha h(h-1)/2+O(N^3/L^2)$.
The error is $O(1/N)$, proving~\eqref{eq:chain}.

\head{The first root}
Deleting $j$ edges of the directed path gives $j+1$ nonempty
intervals. Write $C(-X)=\sum_j c_j X^j$. By~\eqref{eq:sub},
\[
 \frac{c_j}{c_0}=\frac{1}{s^j H_N}
       \sum_{\substack{h_1+\cdots+h_{j+1}=N\\ h_i\ge1}}\prod_i H_{h_i}.
\]
For $j=1$,~\eqref{eq:chain} yields
\[
 \frac{s c_1}{2^N c_0}=2^{-N}\sum_{h=1}^{N-1}\binom Nh
          \exp(-\alpha h(N-h))+o(1)
      =\exp(-\alpha N^2/4)+o(1).
\]
Indeed $h(N-h)=N^2/4-(h-N/2)^2$. Under the binomial distribution
the last square has expectation $N/4$, while $|\alpha|\le1/N^2$
and all exponents stay bounded. The two omitted endpoints cost
$O(2^{-N})$.

For a fixed $T>0$ and $|t|\le T$, put $z=st/2^N$. For all sufficiently
large $N$, equation~\eqref{eq:chain} bounds $H_h/(S^h/h!)$ between
$1/2$ and $3$. Summing multinomial coefficients gives
\[
 \left|\frac{c_j z^j}{c_0}\right|
 \le 2\cdot 3^{j+1} T^j\left(\frac{j+1}{2^j}\right)^N .
\]
From $j=2$ on the successive upper bounds have ratio at most
$3T(2/3)^N$. Their sum is $O_T((3/4)^N)$. We obtain uniformly
\[
           C(st/2^N)/C(0)=1-t\exp(-\alpha N^2/4)+o(1).
\]
The predicted zero $\exp(\alpha N^2/4)$ stays in
$[\exp(-1/4),\exp(1/4)]$. Call this point $t_N$. For any fixed
$0<\delta<1/2$, the polynomial is positive throughout
$[0,t_N-\delta]$ and negative at $t_N+\delta$ for large $N$.
This locates the first positive root and proves~\eqref{eq:pathroot}.

\head{What follows for fixed radius}
If $(0,R)$ contains no positive root on this one path, we first get
$s\ge(\exp(-1/4)-o(1))R2^N$. Hence $S\ge Ns/(N+1)$ grows
exponentially. Now $\alpha N^2\le2N^2/S=o(1)$, so the formula gives
\[
                         s\ge (1-o(1))R2^N.
\]
The preliminary bound matters when $W=1$. At the other extreme,
if $L=N^2$ and $W$ grows exponentially, the first-root formula
requires $s\ge(\exp(1/4)-o(1))R2^N$.
This proves the last assertion of Theorem~\ref{th:range}.
The lower estimate uses~\eqref{eq:rows}. There is no conflict
with Section~\ref{sec:two}, where the target is fixed and the
degree of the polynomial bound depends on its size.\hfill$\square$

\head{A small instance}
With trivial gains, take the three-point order of
Figure~\ref{fig:fork} and one disjoint chain of $13$ points.
Direct enumeration gives $40$ distinct integers for the $40$
isomorphism classes of acyclic digraphs on at most four vertices.
For the $30$
connected classes both polynomials pass the shift test at one
and satisfy $c_0>\sum_{i>0}c_i$, excluding roots from the closed
unit disk. This example requires neither the general digit
construction nor the sufficient bounds~\eqref{eq:rows}.
\sect{Further questions}\label{sec:questions}
\head{Choosing the target}
Can the target in Theorem~\ref{th:scalar} be built deterministically
in polynomial time? Can we recover the input efficiently? For the
support test of Appendix~\ref{app:support} even the existence of a
polynomial-size target remains open.

\head{One shortcut}
Which inputs with a single balanced shortcut does the common weight
determine? When does the table~\eqref{eq:table} locate that shortcut?

\head{The exponential rate}
For fixed group and radius, let $s_N$ be the minimum target size in
Theorem~\ref{th:range}. Does $s_N^{1/N}$ have a limit? Is a base
strictly below two possible for targets of a different form?

\head{Extremal roots}
The three-arm construction has an explicit leading constant on
each ray with $0<\alpha<1/2$. Which graphs minimize the first
positive root at a prescribed number of vertices?

\head{Testing path counts}
Given the spin poset, can one decide whether a component dominates
the path counts of Section~\ref{sec:two}? In the absence of such
a component, can one bound the lengths of the two witnessing words
in Appendix~\ref{app:two} by a computable function of $|Q|$?
\appendix
\sect{Reconstruction from exponent support}\label{app:support}
Theorem~\ref{th:scalar} uses the multiplicities of exponents. The
following deterministic construction needs only the set of exponents
that occur, the support of $I_{D,X}$, and the value at one.

\begin{prop}[Support and order]\label{thm:repair}
For every finite group $\G$ and $N\ge2$ there is a single finite
spin poset $X$ with free action such that $I_{D,X}(u)$ determines
every input on at most $N$ vertices up to switching and directed
isomorphism. Its support together with $I_{D,X}(1)$ suffices.
\end{prop}

\head{The target}
Write $q=|\G|$, $M=\binom N2$ and $d=Mq$. Start with $N$ rows
of base points $(i,h)$, $1\le i\le N$, $h\in\G$. Each row is an
antichain and earlier rows lie below later rows. Right multiplication
acts on the second coordinate. The strict base pairs have $d$ orbits.
A type $s=(i,j,g)$ with $i<j$ consists of the pairs
\[
                        (i,gh)<(j,h),\qquad h\in\G .
\]
Index the types $1,\ldots,d$ by decreasing span $j-i$, breaking ties
arbitrarily. Set
\[
                        L=1+M(Nq+2).
\]
Insert $L^s$ markers at each pair of type $s$ as in
Section~\ref{sec:repair}, so that a type of smaller span receives
more markers. The two endpoints are the anchors.
The generating relations place each marker above its lower anchor
and below its upper anchor. Translate the anchors under the action
while fixing the marker index. This gives a free spin poset $X$ of
size $Nq+q\sum_{s=1}^d L^s$.

For a base pair of type $s=(i,j,g)$ its interval in the original rows
has size $b_s=2+(j-i-1)q$. Let $C_{as}$ count the pairs of type
$a$ with both endpoints in that base interval. This is independent
of the representative. A contained pair has at most the span of
the original pair. At equal span its endpoints are forced.
Consequently $C$ is lower triangular with diagonal one,
$0\le C_{as}\le q$, and the enlarged interval has size
\begin{equation}\label{eq:digits}
                         b_s+\sum_{a=1}^d C_{as}L^a.
\end{equation}

\head{Decoding an arbitrary assignment}

\begin{proof}[Proof of Proposition~\ref{thm:repair}]
As in Figure~\ref{fig:markers}, for $x<y$ use the upper anchor
of $x$ and the lower anchor of $y$ whenever these points are markers.
Leave base points unchanged. The resulting pair satisfies $p\le p'$.

If $p<p'$ has type $s$, the internal markers of $[x,y]$ are exactly
those with both anchors in the base interval $[p,p']$. Accordingly
\eqref{eq:digits} applies with $b_s$ replaced by $b_s+\epsilon$,
where $\epsilon$ counts marker endpoints of $[x,y]$. When $p=p'$
there is only one base point and no internal marker. A singleton
interval contributes one, and an empty interval contributes zero.
None of these last cases records a strict base pair.

For an exponent $w$ in the support write its base-$L$ expansion as
\begin{equation}\label{eq:decomp}
              w=U+\sum_{a=1}^d y_a L^a,\qquad y=Ch .
\end{equation}
Here $h_s$ counts the arcs whose intervals record a strict base pair
of type $s$. There are at most $M$ arcs. Each arc adds at most
$Nq+2$ to $U$, so $U\le M(Nq+2)<L$, and $y_a\le Mq<L$. These bounds
prevent all carries.
Invert $C$ to read $h$. This argument works for every assignment
giving $w$, even when several give the same exponent.

Read $n$ from $I_{D,X}(1)=|X|^n$. The largest $\sum_s h_s$
over the support is the number $e$ of arcs. Each arc contributes
at most once, and sending the vertices to distinct rows in a
topological order with group coordinate $1$ attains the bound.
Now keep just the exponents satisfying
\begin{equation}\label{eq:filter}
                    \sum_s h_s=e,\qquad U=\sum_s b_s h_s .
\end{equation}
The first condition requires a strict base pair on every arc.
With this condition in force the excess in the second condition
is precisely the number of marker endpoints, with incidences
counted separately. Hence every nonisolated vertex has a base image.

Interpret each occurrence of type $(i,j,g)$ as an arc $i\to j$ of
gain $g$. Among the lists passing \eqref{eq:filter}, maximize the
number of distinct row indices. It is at most the number of
nonisolated vertices, and the topological assignment attains that
number. At a maximum every nonisolated vertex has its own row.
If $v,w$ have images $(i,h_v),(j,h_w)$, the recorded type has
gain $h_v g_{vw}h_w^{-1}$. These are exactly the switched gains
for $\eta_v=h_v^{-1}$. Add isolated vertices to reach $n$.
This also handles the edgeless input.
\end{proof}

The size of this target grows at least exponentially in the number
of types, whereas the target for the integer in Theorem~\ref{th:scalar}
has polynomial size.
\sect{Optimal interval tests for the two examples}\label{app:small}

The large general bound contrasts with the small targets needed in
Theorem~\ref{thm:bad}. Here we count the actual points of the target
in \eqref{eq:I}. The next statement concerns these particular pairs.

\begin{prop}\label{prop:small}
The smallest spin poset separating the 25-vertex pair by
$I_{D,Q}(u)$ has four elements. For the 20-vertex pair over
$\G=\zz/2\zz$ the smallest has five. In both cases the single
value $u=2$ suffices at the stated size.
\end{prop}
\begin{proof}
Compare the first and second attachments with the same frame, using
the plus frame in the gain example. Put $K(x,y)=u^{|[x,y]_Q|}$.
Fix a tuple $y=(y_0,y_1,y_2,y_3)$ of spins on the four $V_i$. Let
$R(y)$ be the sum of the frame weights with these spins and $L(y)$
the sum on the roots
and terminals for the first attachment. The frame and the attachment
interact only through $y$, so the product $R(y)L(y)$ is the
conditional sum.
The second attachment replaces $L(y)$ by
$L(\pi y)$, since the four roots can be relabeled simultaneously
with the four boundary entries. Even permutations preserve $R$.
If the tuple has a repeated value, an odd transposition fixes it,
so its orbit under even permutations is its full permutation orbit.
The two attachment sums agree over that orbit. Order the points
of $Q$ arbitrarily to list each four-element subset as an ordered
tuple $Y$. On its 24 arrangements the difference is
\begin{equation}\label{eq:det}
   (R(Y)-R(\pi Y))\,A(Y),\qquad
   A(Y)=\sum_{\sigma\in S_4}\operatorname{sgn}(\sigma)L(\sigma Y).
\end{equation}
This proves the lower bound of four elements.

Suppose $\G=\zz/2\zz$ and $|Q|=4$. A trivial action cannot
detect gains. An automorphism of $Q$ that is an odd permutation of
its points forces $A(Y)=0$, since
applying it throughout the attachment preserves all identity-gain
weights and reverses the sign. Otherwise the nontrivial involution
must exchange two pairs.
Its two orbits are antichains. Comparisons between them have a
single direction by transitivity and invariance, and form either
the empty relation, a matching or the complete bipartite relation.
The first and last admit odd automorphisms. For a matching, $Q$
is two disjoint two-element chains. If the terminal spins are equal
or incomparable, exchange them as in Lemma~\ref{lem:local}. Otherwise
they lie on one chain. The two spins of the other chain give the
same pair of weights $(1,1)$ against the terminals. There are at
most three different pairs of weights on the four roots. The
equal-row interchange in that lemma again applies. This proves the
second lower bound.

For the upper bounds take $Q=\{0<1<2\}\sqcup\{3\}$ with trivial
action in the first case. In the second take $0<2<4$ and $1<3<4$
with no further generating relations, and involution $(0\,1)(2\,3)$.
We give details of a short calculation modulo $101$ at $u=2$.
Pin the two terminal spins to $a,b$. For $i=0,1,2,3$ set
\[
       (w_0(x),w_1(x),w_2(x),w_3(x))
        =(1,K(x,a),K(x,b),K(x,a)K(x,b)).
\]
Each root $U_i$ sees every entry of $Y$ except one. Summing its
spin and expanding a determinant gives
\[
 A(Y)=\sum_{a,b\in Q}K(a,b)
       \det\left[\sum_{x\in Q}w_i(x)
                   \prod_{l\ne j}K(x,Y_l)\right]_{i,j=0}^3.
\]
To evaluate $R$, sum over the three spins at $C_0,C_1,C_2$.
For each choice multiply, over frame sinks $v$, the independent
sums $\sum_{x\in Q}\prod_{p\to v}K(x_p g_{pv},x)$, where the parent
spins are the fixed $Y_i$ or the chosen $C$-spins. These formulas
give the following residues. Each column uses the displayed order
of its four entries.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & \multicolumn{1}{c}{25 vertices} &\multicolumn{5}{c}{20 vertices}\\
\cmidrule(lr){2-2}\cmidrule(lr){3-7}
$Y$ & $0123$ & $0123$ & $0124$ & $0134$ & $0234$ & $1234$\\
\midrule
$R(Y)-R(\pi Y)$ & 94 & 0 & 14 & 87 & 36 & 65\\
$A(Y)$ & 25 & 30 & 44 & 57 & 51 & 50\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The sums of the products in \eqref{eq:det} are $27$ and $56$
modulo $101$, respectively. Both are nonzero.
\end{proof}
\newpage
\sect{A criterion for paths and cycles}\label{app:two}
Let $Q_1,\ldots,Q_b$ be the components of the comparability graph
of $Q$, and put $s=|Q|$. Write $Z_i$ for the matrix
$(\one_{\{x\le y\}})_{x,y\in Q_i}$. A word in $+,-$ describes a path:
travelling along the path, record $+$ for each edge that agrees with
the traversal and $-$ for each opposed edge. For such a word $w$, form
$M_i(w)$ by multiplying $Z_i$ for each $+$ and $Z_i^\tr$ for each
$-$ in order. The empty product is the identity. Define
\[
 \lambda_i(w)=\twonorm{M_i(w)},\qquad
 W(w)=\{i:\lambda_i(w)=\max_j\lambda_j(w)\},
\]
using the Euclidean operator norm.

\begin{prop}[Degree two]\label{prop:two}
Fix the spin poset $Q$ and its action. A component dominates the
path counts of Section~\ref{sec:two} if and only if its index belongs
to $W(w)$ for every word $w$. The following alternatives hold.
\begin{enumerate}
\item If some component belongs to $W(w)$ for every word $w$, both
polynomials on every connected input of maximum degree at most two
and at most $N$ vertices, where $N\ge2$, have no zero in
\[
        |z|<\big[s^2(N-1)(N+1)^{s(s-1)}\big]^{-1}.
\]
This radius is an admissible shift for both models.
\item Otherwise both models have positive roots of size
$\exp(-\Theta(N))$ on inputs of order at most $N$ with identity
gains. Paths suffice for $C$ and even cycles suffice for $F$.
\end{enumerate}
\end{prop}
\begin{proof}
\emph{The path counts.}
On a path, switching the spin coordinates successively along the
edges removes all gains. Write $H_i(w)=\one^\tr M_i(w)\one$ and
$H(w)=\sum_i H_i(w)$. The number of satisfying assignments on a
path is $H(w)$. Since the entries are nonnegative,
\[
 \lambda_i(w)\le H_i(w)\le |Q_i|\lambda_i(w).
\]
Thus a common maximizing component $i$ has $H_i(w)\ge H(w)/s$.
Conversely suppose $H(w)\le K H_i(w)$ for some fixed $K,i$ and
every word. Write $w^*$ for the reversed word with signs exchanged.
Apply this inequality to $(ww^*)^k$. For every $j$ the matrix
$M_j(ww^*)=M_j(w)M_j(w)^\tr$ is positive semidefinite. Hence
$\lambda_j(w)^{2k}\le K |Q_i|\lambda_i(w)^{2k}$. Taking $2k$-th
roots and passing to the limit gives $i\in W(w)$.

\head{Fixing an endpoint}
Assume such an $i$ exists. In any component, the counts of
assignments on one identity-gain path with at most $N$ vertices and
with either of two prescribed final spins have ratio at most
$B_N=(N+1)^{s(s-1)}$. Divide the word into maximal runs of equal
sign. In one run the number of weak sequences is at most
$(N+1)^{s-1}$, by extending the order of the spin poset to a linear order and
recording all but one multiplicity. For at most $s$ runs this
suffices, since a constant assignment realizes any endpoint.
Otherwise take the last $s$ runs. Any two spins in the component
can be joined by a shortest comparability path of length at most
$s-1$. Its directions alternate by transitivity. Skip the first
run if needed, make one move in each successive run and use equality
elsewhere. Each entry of the product on this suffix is therefore
between one and $B_N$. Multiplying by the nonnegative prefix counts
proves the ratio bound. Reversal gives the same bound at the
other endpoint.

\head{Merging two parts}
Write $P(-X)=\sum_j c_j X^j$. On a path all eligible spanning forests
contribute their positive weights $N(J)/s^{c(J)}$. On a cycle this
holds for $j\ge1$. At $j=0$ subtract the full count divided by $s$
from the sum of normalized tree counts. These statements follow
from~\eqref{eq:sub}. In particular $c_0$ is at least the sum of the normalized weights of
all spanning trees except any one fixed tree. The omitted tree
counts every full assignment.

A forest with $j+2$ parts has at least $j+1$ adjacent pairs. For each
pair add one joining edge, choosing it so that the resulting tree,
if any, avoids the excluded tree on a cycle. With two parts
left on a cycle there are two choices. Adding an edge preserves
dijoins. Switch the entire merged path to identity gains before
choosing $Q_i$ on either part. This restriction keeps at least $1/s$ of
all assignments. For any assignment on the first part prescribe
the same spin at the joining endpoint of the second. This keeps at
least $1/(sB_N)$ of the restricted count there. The loss of one
component multiplies the normalization by $s$. Thus the new
normalized weight is at least $1/(s^2 B_N)$ times the original.
Each result arises by at most $n-1-j$ deletions. Consequently
\[
 (j+1)c_{j+1}\le s^2 B_N(n-1-j)c_j .
\]
Apply~\eqref{eq:rate} with $\eta=1/(s^2B_N)$ and use $n\le N$.
The one-vertex polynomial is constant.

\head{Two paths with different maximizing components}
Suppose no component dominates. We first find two words $u,v$
with $W(u)\cap W(v)=\varnothing$.
Choose $u$ with a smallest possible maximizing set, then $v$ whose
maximizing set omits a member of $W(u)$. If they overlap, take
the word
\[
                   (uu^*)^k\,(+-)^s\,(vv^*)^k .
\]
On each component the middle matrix has every entry at least one.
Indeed $Z_i Z_i^\tr$ has a positive diagonal and is positive on
comparable pairs. For an index in the intersection the norm of
the product is at least $\lambda_i(u)^{2k}\lambda_i(v)^{2k}$,
by testing between nonnegative unit top eigenvectors of the two
outer factors. Such vectors exist by taking absolute values in
the Rayleigh quotient. Outside the intersection the product norm
is bounded above by a fixed constant times the corresponding
strictly smaller exponential. For large $k$ the maximizing set of the new word is
therefore contained in $W(u)\cap W(v)$, contradicting minimality. In particular $u,v$ are both nonempty.

Use the periods $A=uu^*$ and $B=vv^*$. Their component norms
are the squares of the original norms. Put
\[
 L=\max_i\lambda_i(A),\quad M=\max_i\lambda_i(B),\qquad
 \theta=\frac{\max_i\lambda_i(A)\lambda_i(B)}{LM}<1 .
\]
\head{The sign change}
Take two paths with words $A^k,B^k$ and identity gains. For $C$ join them in order by
a forward edge. For $F$ also close the cycle by a forward edge.
Both connectors agree with the traversal. The order $n$ is
$k(|A|+|B|)+2$. The cycle is even and has at least two edges of
each direction for $k\ge2$, so it is acyclic as oriented and
has no shortcut.

Divide the coefficients $c_j$ by $(LM)^k$, writing $d_j$ for
the results. Removing the connectors leaves both paths. This is
a dijoin on the cycle, since any directed cut of a cycle contains
an edge of each traversal direction. Hence $d_1\ge1/s^2$ by the
norm bound and symmetry of the period matrices. A spanning tree
forces all images into a single component. Even if one edge of
a period is removed, all but one whole period survive, with
two fragments of bounded length. Submultiplicativity of the norm
therefore gives $d_0\le K n\theta^k$ for a fixed $K$.

More generally, deleting $r$ edges breaks at most $r$ periods.
Discard any remaining connector constraints. At most $r+2$ path
pieces remain, with at most two partial periods per piece. Their
counts are bounded by multiplying norms of whole periods and a
fixed factor per piece for endpoints, components and fragments.
As $L,M\ge1$, the product is at most $K^{r+2}(LM)^k$ after enlarging
$K$. There are at most $n^r$ deletion sets. Since $r=j$ on a path
and $r=j+1$ on a cycle, $d_j\le K^{j+3} n^{j+1}$ for $j\ge2$.

At $z=\theta^{k/2}$ the constant term is $o(z)$ while the absolute
tail from $j=2$ on is $O(n^3 z^2)=o(z)$. Thus $P(z)<0$ for large
$k$. Taking the largest $k$ allowed by $N$ gives $k=\Theta(N)$.
The general lower bound of Section~\ref{sec:lower} completes
the exponential estimate.
\end{proof}

\head{Minimality of the seven-spin example}
If there is an injective order-preserving map from $Q_j$ to $Q_i$,
every path assignment into $Q_j$ maps injectively to one into
$Q_i$. The map need only preserve existing comparisons.
Thus a singleton never poses a problem and a two-point component
maps into every nonsingleton component. With at most six spins the
only remaining case consists of two connected triples. If one
is a chain it receives such a map from the other by linear extension.
Two isomorphic forks have equal path counts. For opposite forks
the order matrices, after relabeling, are $I+ab^\tr$ and $I+ba^\tr$
with $a,b$ orthogonal indicator vectors. The orthogonal map
interchanging their unit directions and fixing the orthogonal
complement conjugates the first matrix to the second. It also
conjugates their transposes, hence every pair of corresponding word
products. The two norms agree for all words. By
Proposition~\ref{prop:two} at least one component always dominates
when $s\le6$. The example of Section~\ref{sec:two} proves sharpness.

\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3.6pt plus 1pt}
\bibitem{AS} K. Adiprasito and R. Sanyal.
\href{https://arxiv.org/abs/1405.7368v6}{Relative Stanley--Reisner theory
and upper bound theorems for Minkowski sums}. arXiv:1405.7368.

\bibitem{AKW} A. Atserias, P.~G. Kolaitis and W.-L. Wu.
\href{https://arxiv.org/abs/2101.12733}{On the expressive power of
homomorphism counts}. In \emph{36th Annual ACM/IEEE Symposium on
Logic in Computer Science}, 2021, 1--13.

\bibitem{AB} J. Awan and O. Bernardi.
\href{https://arxiv.org/abs/1610.01839}{Tutte polynomials for directed
graphs}. \emph{J. Combin. Theory Ser. B} \textbf{140} (2020), 192--247.

\bibitem{BH} D. Bakry and N. Huet.
\href{https://arxiv.org/abs/math/0601605}{The hypergroup property and
representation of Markov kernels}. arXiv:math/0601605.

\bibitem{Total} P. Berthom\'e, R. Cordovil, D. Forge, V. Ventos and
T. Zaslavsky. \href{https://people.math.binghamton.edu/zaslav/Tpapers/ecr.pdf}{An elementary chromatic reduction for gain graphs and special
hyperplane arrangements}. \emph{Electron. J. Combin.} \textbf{16}
(2009), R121.

\bibitem{BM} H. Bruggesser and P. Mani.
\href{https://doi.org/10.7146/math.scand.a-11045}{Shellable decompositions
of cells and spheres}. \emph{Math. Scand.} \textbf{29} (1971), 197--205.

\bibitem{CG} J.-Y. Cai and A. Govorov.
\href{https://doi.org/10.4230/LIPIcs.ITCS.2020.17}{On a theorem of
Lov\'asz that $\operatorname{hom}(\cdot,H)$ determines the isomorphism
type of $H$}. In \emph{ITCS 2020}, LIPIcs \textbf{151}, article 17.

\bibitem{CD} M. Cavaleri and A. Donno.
\href{https://arxiv.org/abs/2111.12428}{On cospectrality of gain graphs}.
\emph{Spec. Matrices} \textbf{10} (2022), 343--365.

\bibitem{BigO} D. Chistikov, S. Kiefer, A.~S. Murawski and D. Purser.
\href{https://lmcs.episciences.org/9217}{The Big-O Problem}.
\emph{Log. Methods Comput. Sci.} \textbf{18}(1) (2022), article 40.

\bibitem{CLP} J. Clancy, T. Leake and S. Payne.
\href{https://web.ma.utexas.edu/users/sampayne/pdf/NoteOnTutte.pdf}{A note
on Jacobians, Tutte polynomials, and two-variable zeta functions of
graphs}. \emph{Exp. Math.} \textbf{24} (2015), 1--7.

\bibitem{Crapo} H.~H. Crapo. The Tutte polynomial.
\emph{Aequationes Math.} \textbf{3} (1969), 211--229.

\bibitem{DT} K. Dohmen and M. Trinks.
\href{https://doi.org/10.37236/4356}{An abstraction of Whitney's
broken circuit theorem}. \emph{Electron. J. Combin.} \textbf{21}
(2014), P4.32.

\bibitem{Comp} S. Farhat. \emph{Different orientations with the same
quasisymmetric $B$-function}. Hexagon preprint 2612.05281v1,
\href{https://hexagonmath.org/2612.05281v1}{version 1},
Section 2, Lemma 1, p.~3.
\href{https://doi.org/10.5281/zenodo.25466159}{doi:10.5281/zenodo.25466159}.

\bibitem{Duran} A.~J. Dur\'an.
\href{https://doi.org/10.1016/j.indag.2024.11.007}{Asymptotic for the
rightmost zeros of Bell and Eulerian polynomials}.
\emph{Indag. Math.} \textbf{36} (2025), 1005--1025.
\href{https://arxiv.org/abs/2404.03249}{Author version}.

\bibitem{FJ} J. Faben and M. Jerrum.
\href{https://doi.org/10.4086/toc.2015.v011a002}{The complexity of parity graph homomorphism:
an initial investigation}. \emph{Theory Comput.} 11 (2015), 35--57.

\bibitem{FoZ} D. Foata and D. Zeilberger.
\href{https://doi.org/10.1016/0377-0427(95)00254-5}{Graphical major indices}.
\emph{J. Comput. Appl. Math.} \textbf{68} (1996), 79--101.

\bibitem{FZ} D. Forge and T. Zaslavsky.
\href{https://arxiv.org/abs/1306.6132}{Lattice points in orthotopes
and a huge polynomial Tutte invariant of weighted gain graphs}.
\emph{J. Combin. Theory Ser. B} \textbf{118} (2016), 186--227.

\bibitem{GGN} D. Garijo, A. Goodall and J. Ne\v{s}et\v{r}il.
\href{https://doi.org/10.1016/j.ejc.2011.03.012}{Distinguishing graphs
by their left and right homomorphism profiles}.
\emph{European J. Combin.} \textbf{32} (2011), 1025--1053.

\bibitem{KT} T. K\'alm\'an and L. T\'othm\'er\'esz.
\href{https://doi.org/10.1137/23M1615437}{Degrees of interior polynomials
and parking function enumerators}. \emph{SIAM J. Discrete Math.}
\textbf{39} (2025), 631--656. \href{https://arxiv.org/abs/2304.03221}{Author version}.

\bibitem{KRS} V. Kumar, K.~A. Ross and A.~I. Singh.
\href{https://doi.org/10.1007/s00233-019-10003-6}{Hypergroup
deformations of semigroups}. \emph{Semigroup Forum} \textbf{99} (2019), 169--195.
\href{https://arxiv.org/abs/1707.09004}{Author version}.

\bibitem{Add} V. Kumar, K.~A. Ross and A.~I. Singh.
\href{https://doi.org/10.1007/s00233-019-10023-2}{An addendum to
\emph{Hypergroup deformations of semigroups}}. \emph{Semigroup Forum} \textbf{99} (2019), 196--197.

\bibitem{LV} M. Las Vergnas.
\href{https://arxiv.org/abs/1205.5247}{The Tutte polynomial of a morphism
of matroids 5. Derivatives as generating functions of Tutte activities}.
arXiv:1205.5247.

\bibitem{Lov} L. Lov\'asz.
\href{https://lovasz.web.elte.hu/bookxx/hombook-almost.final.pdf}{\emph{Large
Networks and Graph Limits}}. American Mathematical Society, 2012.

\bibitem{M} T. Miezaki, A. Munemasa, Y. Nishimura, T. Sakuma and S. Tsujie.
\href{https://doi.org/10.2969/jmsj/93359335}{Universal graph series, chromatic functions,
and their index theory}. \emph{J. Math. Soc. Japan} 78 (2026), 471--494.

\bibitem{Sch} J. T. Schwartz.
\href{https://doi.org/10.1145/322217.322225}{Fast probabilistic algorithms for verification
of polynomial identities}. \emph{J. ACM} 27 (1980), 701--717.

\bibitem{Sta} R.~P. Stanley.
\href{https://doi.org/10.1016/0001-8708(74)90030-9}{Combinatorial reciprocity
theorems}. \emph{Adv. Math.} \textbf{14} (1974), 194--253.

\bibitem{StanleyCC} R.~P. Stanley.
\href{https://doi.org/10.1007/b139094}{\emph{Combinatorics and
Commutative Algebra}}. Second edition, Birkh\"auser, 1996.

\bibitem{StanleyEC} R.~P. Stanley.
\emph{Enumerative Combinatorics}, vol.~1, second edition,
Cambridge University Press, 2012.

\bibitem{TCK} B. ten Cate, P.~G. Kolaitis and A.~\'A. Kristj\'ansson.
\href{https://doi.org/10.4230/LIPIcs.MFCS.2025.34}{Adaptive query
algorithms for relational structures based on homomorphism counts}.
In \emph{MFCS 2025}, LIPIcs \textbf{345}, article 34.
\href{https://arxiv.org/abs/2504.16567}{Full version with Appendix D}.

\bibitem{White} J.~A. White.
\href{https://doi.org/10.7151/dmgt.2385}{Burnside chromatic polynomials
of group-invariant graphs}. \emph{Discuss. Math. Graph Theory}
\textbf{43} (2023), 55--76.

\bibitem{Voit} M. Voit.
\href{https://doi.org/10.1017/S1446788700033012}{Factorization of
probability measures on symmetric hypergroups}.
\emph{J. Austral. Math. Soc. Ser. A} \textbf{50} (1991), 417--467.

\bibitem{Wu} W.-L. Wu.
\href{https://escholarship.org/uc/item/4647715d}{\emph{A Study of
the Expressive Power of Homomorphism Counts}}.
Ph.D. thesis, University of California, Santa Cruz, 2023.

\bibitem{Z} T. Zaslavsky.
\href{https://people.math.binghamton.edu/zaslav/Tpapers/tfs.pdf}{Totally
frustrated states in the chromatic theory of gain graphs}.
\emph{European J. Combin.} \textbf{30} (2009), 133--156.

\bibitem{Zi} R. Zippel.
\href{https://doi.org/10.1007/3-540-09519-5_73}{Probabilistic algorithms for sparse polynomials}.
\emph{LNCS} 72 (1979), 216--226.

\end{thebibliography}
\endgroup
\end{document}